\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,includefoot]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,booktabs,array,enumitem}
\usepackage[bookmarksnumbered,hidelinks,
  pdftitle={Complexity and Duality of Perfect Secret-Sharing Schemes},
  pdfauthor={Or Lasri},
  pdfsubject={Perfect secret sharing, dual access structures, and matroid ports},
  pdfkeywords={secret sharing, access structures, duality, information ratio, matroid ports}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{definition}[theorem]{Definition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\secret}{\mathsf{S}}
\newcommand{\share}{\mathsf{sh}}
\newcommand{\Recon}{\mathsf{Recon}}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\wt}{\widetilde}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\sal}{s_*}

\title{Complexity and Duality of\\Perfect Secret-Sharing Schemes}
\author{Or Lasri\\
  Faculty of Computer and Information Science,\\
  Ben Gurion University, Beer Sheva, Israel\\
  \href{mailto:orshlomo@post.bgu.ac.il}{\texttt{orshlomo@post.bgu.ac.il}}}
\date{December 22, 2026}

\begin{document}
\pdfbookmark[0]{Complexity and Duality of Perfect Secret-Sharing Schemes}{start}
\maketitle

\begin{abstract}
In a secret-sharing scheme, a dealer distributes a secret among a set of parties such that every authorized set can reconstruct the secret and every unauthorized set learns no information about it. The collection of authorized sets is called an access structure. The dual of an access structure $\Gamma$ is the access structure $\Gamma^*$ in which a set is authorized if and only if its complement is unauthorized in $\Gamma$.

In this paper, we study how large the gap between the optimal information ratios of $\Gamma$ and $\Gamma^*$ can be. The information ratio of a scheme is the maximum share size divided by the size of the secret. We denote the infimum of this ratio over all perfect schemes realizing $\Gamma$, for secrets of arbitrary size, by $\sigma(\Gamma)$. For every sufficiently large $n$, we prove the existence of an $n$-party access structure $\Gamma$ such that $\sigma(\Gamma^*)=1$ and $\sigma(\Gamma)=\Omega(n^{10/3571})$. The dual admits perfect schemes with information ratios arbitrarily close to one. This does not imply that $\Gamma^*$ admits an ideal scheme. If we allow $\sigma(\Gamma^*)$ to grow, we obtain a multiplicative gap of $\Omega(n^{1/320})$. We obtain this gap both for $\sigma(\Gamma^*)=O(n^{0.1164})$ and for $n-1<\sigma(\Gamma^*)\le n$.

Our constructions amplify a weighted information inequality by substituting access structures for parties. We improve the exponent by grouping parties according to the accumulated upper bounds on their share sizes in the dual schemes. Peng's perfect realization theorem supplies the upper bounds and his gap theorem allows us to apply the weighted inequality to partial information.

We also study the optimal information ratio of matroid ports. Using constructions of Csirmaz and Helgason, we show that a lower bound of $L(n)$ for general access structures implies a lower bound of $L(n)/n$ for matroid ports on $n^2$ parties. Applying the lower bound of B{\l}asiok, Champion, Cini, Lou, and Malavolta, we obtain an $N$-party matroid port with optimal information ratio at least $N^{(1/4-o(1))\log_2\log_2 N}$ for every sufficiently large $N$.
\end{abstract}

\phantomsection\pdfbookmark[1]{AI Disclosure}{ai}
\subsection*{AI Disclosure}
I formulated the research questions, suggested mathematical approaches and relevant literature, and guided the research process. OpenAI's ChatGPT and Codex systems contributed substantially to developing the constructions and proofs, optimizing parameters, and drafting the manuscript. Separate AI agents reviewed the arguments, and Python programs using exact arithmetic verified the numerical certificates. The proofs have not undergone formal verification or independent human review.

\section{Introduction}\label{sec:intro}
Consider a secret-sharing scheme in which the dealer shares a bit $s$ among $n$ parties and reconstruction requires all $n$ parties. The dealer can choose $n$ bits uniformly at random subject to the condition that their sum modulo two is $s$, and give one bit to each party. Every set of at most $n-1$ parties learns no information about $s$. In the dual access structure, every party can reconstruct the secret by itself. In this case, the dealer simply gives $s$ to each party. Thus, although the two access structures have very different authorized sets, the optimal share size in both cases is one bit.

Does this equality hold for every access structure and its dual? To state the question for secrets of arbitrary size, let $P=\{p_1,\ldots,p_n\}$ be a set of parties and let $\Gamma$ be an access structure over $P$, i.e., a monotone collection of authorized sets. Its dual is
\[
 \Gamma^*=\{A\subseteq P:P\setminus A\notin\Gamma\}.
\]
A secret-sharing scheme realizing $\Gamma$ enables every authorized set to reconstruct the secret and reveals no information about the secret to any unauthorized set. The \emph{information ratio} of a scheme is its maximum share size divided by the size of the secret. We denote by $\sigma(\Gamma)$ the infimum of this ratio over all perfect secret-sharing schemes realizing $\Gamma$. Equivalently, one can take the infimum of the maximum share entropy divided by the secret entropy \cite[Corollary 1.2]{peng}. We use share sizes in the constructions and entropy inequalities in the lower bounds.

\lead{The two duality conjectures}
There are two reasons to expect symmetry. The infimum $\lambda(\Gamma)$ over linear schemes, allowing vector secrets, is an upper bound on $\sigma(\Gamma)$. Relaxing the joint entropies to set functions satisfying the polymatroid axioms and the access equations gives a lower bound $\kappa(\Gamma)$. Both bounds are invariant under duality \cite[Claims 13 and 14]{cs}. Thus both $\sigma(\Gamma)$ and $\sigma(\Gamma^*)$ lie in the same interval $[\kappa(\Gamma),\lambda(\Gamma)]$. Whenever the endpoints coincide, duality preserves the optimum.

Mart{\'i}-Farr{\'e} and Padr{\'o} \cite[Section 3, after Corollary 3.5]{mp} asked whether the optimum itself is invariant. Csirmaz \cite[Conjectures 1 and 2]{cs} formulated the following two conjectures.
\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=1.8em]
\item \textbf{Complexity.} Does $\sigma(\Gamma)=\sigma(\Gamma^*)$ hold for every access structure?
\item \textbf{Ideality.} If $\Gamma$ admits a perfect scheme of ratio one, must $\Gamma^*$ also admit such a scheme?
\end{enumerate}
A scheme of ratio one is \emph{ideal}. The second conjecture concerns attainment of the infimum. Section~\ref{sec:ranks} explains the equivalence of the entropy and alphabet conventions for ideality. An access structure of optimal information ratio one admits, for each $\varepsilon>0$, a perfect scheme of ratio at most $1+\varepsilon$. Each scheme has zero error and exact privacy. The secret lengths may grow, and no single scheme need attain ratio one.

Kapre \cite[Theorem 1]{kapre} disproved Conjecture~1 for perfect sharing. Peng \cite[Theorem 6.1]{peng} gave a pair of dual access structures on nine parties with one optimum equal to one and the other at least $336/335$. No finite-alphabet scheme attains the first infimum. Thus neither side is ideal, and Conjecture~2 remains open.

These examples give fixed gaps. How fast can $\sigma(\Gamma)/\sigma(\Gamma^*)$ grow with the number of parties? Can the growth be polynomial even if $\sigma(\Gamma^*)=1$? Can we improve the exponent if we allow $\sigma(\Gamma^*)$ to grow with $n$? We give polynomial separations in both regimes. In the first regime the cheaper side itself exhibits a gap between linear and unrestricted sharing, since $\lambda(\Gamma^*)=\lambda(\Gamma)\ge\sigma(\Gamma)$.

\lead{Matroids and secret sharing}
A matroid abstracts linear dependence. Its rank $r_M(A)$ is the size of a largest independent subset of $A$. Let $o$ be the dealer and let the other points be the parties. The \emph{port} at $o$ authorizes $A$ if and only if $A$ spans $o$, i.e., $r_M(A\cup\{o\})=r_M(A)$. For example, the uniform matroid with $r_M(A)=\min\{t,|A|\}$ gives the $t$-out-of-$n$ threshold rule. Taking the dual matroid gives the dual access structure at the same point.

Brickell and Davenport \cite[Theorem 1]{bd} showed that a connected ideal scheme induces a matroid. More generally, Mart{\'i}-Farr{\'e} and Padr{\'o} \cite[Theorems 3.9 and 4.4]{mp} showed that $\kappa$ is dual invariant and that $\kappa(\Gamma)=1$ characterizes nontrivial matroid ports. Consequently, when $\sigma(\Gamma^*)=1$ we have $1\le\kappa(\Gamma)=\kappa(\Gamma^*)\le\sigma(\Gamma^*)=1$. Both structures must be ports. A large separation in this regime therefore requires a large lower bound for a port.

The difficulty is that the matroid rank itself satisfies every basic Shannon inequality and every access equation, with dealer rank one and all singleton ranks at most one. These constraints alone can therefore never certify a lower bound above one for a port. Non-Shannon inequalities do better. Beimel, Livne and Padr{\'o} \cite[Theorems 22 and 25]{blp} proved lower bounds of $10/9$ and $11/10$ for the two V{\'a}mos ports. Both bounds concern a fixed number of parties.

\par\medskip\noindent\textbf{How large can the information ratio of a matroid port be?}\enspace
Dropping the constraint on the dual gives a separate extremal problem. Can the optimal ratio of an $N$-party port grow faster than every polynomial in $N$, even for arbitrarily long secrets? The answer is yes.

The reason is that every access structure on $n$ parties can be encoded by a port on $n^2$ parties. Combining the constructions of Csirmaz and Helgason \cite{cs97,hel,cs} replaces each party by a block of $n$ points. Giving that party all the shares in its block recovers the original access structure and costs a factor of at most $n$. The superpolynomial lower bound of B{\l}asiok et al.\ \cite[Theorem 1]{bl} survives this loss. The argument gives no upper bound on the dual cost, which is precisely the extra information needed for a separation.

\subsection{Our Results}\label{sec:statements}
Our first construction keeps $\sigma(\Gamma^*)=1$ and gives separation exponent $\alpha_0$. Our second construction allows $\sigma(\Gamma^*)$ to grow as $n^\beta$. The guaranteed exponent increases with $\beta$ until $\beta=\beta_*$, where it reaches $\alpha_*$. Section~\ref{sec:strategy} explains how the number of parties and the two information ratios determine the exponents in \eqref{eq:constants}.

We count only the parties receiving shares. The dealer is not counted. All finite decimals are exact unless indicated otherwise.

Both theorems use the inequality of Makarychev et al.\ \cite[Theorem 1]{mmrv}, Mat{\'u}{\v s}'s extension theorem \cite{matus} as stated in \cite[Theorem 9]{cs}, Csirmaz's splitting construction \cite[Lemma 10 and Theorem 12]{cs}, and Peng's realization and gap theorems \cite[Theorems 1.1 and 5.1, Corollary 1.2]{peng}. The port assertion uses \cite[Theorems 3.9 and 4.4]{mp}.

\begin{theorem}[A dual with optimal information ratio one]\label{thm:unit}
For every sufficiently large $n$ there is an access structure $\Gamma$ on $n$ parties with
\[
 \sigma(\Gamma^*)=1,\qquad \sigma(\Gamma)=\Omega(n^{\alpha_0}),
 \qquad \alpha_0>10/3571=1/357.10 .
\]
Both structures can be taken to be matroid ports.
\end{theorem}

Our second result gives a tradeoff between the information ratio of the dual and the separation we obtain. We can prescribe $\sigma(\Gamma^*)$ up to an additive error of less than one. For example, for $\beta=1$ we obtain a separation of $\Omega(n^{1/320})$ even when every scheme realizing $\Gamma^*$ has information ratio greater than $n-1$. For Theorem~\ref{thm:trade} we also use B{\l}asiok et al.\ \cite[Theorem~1]{bl} to control $\sigma(\Gamma^*)$.

\pagebreak[3]
\begin{theorem}[Allowing the information ratio of the dual to grow]\label{thm:trade}
For every fixed $0<\beta\le\beta_*$ and all sufficiently large $n$, there is an $n$-party structure $\Gamma$ with
\[
 n^\beta-1<\sigma(\Gamma^*)\le n^\beta,\qquad
 \frac{\sigma(\Gamma)}{\sigma(\Gamma^*)}=\Omega\bigl(n^{(1+\beta)\alpha_0}\bigr).
\]
For $\beta_*\le\beta\le1$ and every fixed $0<\eta<1$, we can achieve the same interval for $\sigma(\Gamma^*)$ and a separation of $\Omega(n^{(1-\eta)\alpha_*})$, where $\alpha_*=(1+\beta_*)\alpha_0$.

In particular $\beta_*<0.1164$. At $\beta=1$ we have
\[
 n-1<\sigma(\Gamma^*)\le n,\qquad
 \frac{\sigma(\Gamma)}{\sigma(\Gamma^*)}=\Omega(n^{1/320}),\qquad
 \sigma(\Gamma)=\Omega(n^{1+1/320}).
\]
\end{theorem}
\noindent Here $1/\alpha_0\simeq357.09996$, $1/\alpha_*\simeq319.87552$ and $\beta_*\simeq0.116372$. For $1/320$ take $\eta=1/5000$. Appendix~\ref{app:rates} gives the exact comparisons.

The next corollary follows directly from Csirmaz's construction \cite[Theorem 3.5 and converse after Proposition 2.3]{cs97} and Helgason's expansion \cite{hel} as in \cite[Theorem 12(a)]{cs}.
\begin{corollary}[Transfer to matroid ports]\label{cor:transfer}
For every access structure $\Gamma$ on $n$ parties and every integer $N\ge n^2$, there is a matroid port $\widehat{\Gamma}$ on $N$ parties with $\sigma(\widehat{\Gamma})\ge\sigma(\Gamma)/n$.
\end{corollary}
Applying Corollary~\ref{cor:transfer} to the bound of B{\l}asiok et al.\ \cite[Theorem 1]{bl} gives the next result.
\begin{corollary}[Superpolynomial complexity of matroid ports]\label{cor:port}
For every sufficiently large $N$ there is a matroid port $\widehat{\Gamma}_N$ on $N$ parties with
\[
 \sigma(\widehat{\Gamma}_N)\ge N^{(1/4-o(1))\log_2\log_2 N}.
\]
\end{corollary}
Section~\ref{sec:ports} proves both corollaries independently of the amplification.

\subsection{Overview of the Proofs and Derivation of the Exponents}\label{sec:strategy}
\begingroup
\setlength{\abovedisplayskip}{7pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 1pt}
The main obstacle to iterating a fixed separation is correlation. Even if we substitute the same access structure into every position, the shares in one block may depend on all the others. We need a lower bound that survives such dependencies.

\lead{A weighted inequality}
We first construct an access structure $\Gamma$ on 104 parties such that $\sigma(\Gamma^*)=1$. For every perfect scheme realizing $\Gamma$, the random secret $\secret$ and the random shares $Y_1,\ldots,Y_{104}$ satisfy
\[
 H(\secret)\le\sum_i w_i H(Y_i),\qquad w_i\ge0,\qquad \sum_i w_i=96/99.
\]
If the inequality holds after $k$ rounds with total weight $W_k$, then $\sigma(\Gamma_k)\ge1/W_k$. We want $W_k$ to decay quickly while keeping the number of parties small.

To propagate the inequality we replace each active party by an OR of copies. In one reserved copy we expose all but a pivotal share of an authorized set. In each of the other copies we expose the shares of an unauthorized set. The chain rule bounds the loss in the projected inequality by a joint entropy. A random order of exposure at each of 55 pivotal positions saves part of that entropy. Sections~\ref{sec:project}--\ref{sec:save} establish these estimates.

\lead{The cost of grouping}
Grouping reduces the number of parties from 104 to 71 and the total weight to $33/99$. The dual now has simultaneous asymptotic share bounds $1\le b_i\le11$ with $\sum_i w_i b_i=96/99$. Let $d_i$ be the product of these bounds along the branch leading to $i$. We stop grouping as soon as $d_i\ge B$. The last factor is at most eleven, so $d_i\le11B$ throughout the tree. With $B=1$ we never group.

\lead{Choosing the parameters}
At depth $k$, an active party of weight $w_i$ gets $1.05K_kw_i+O(1)$ copies, where $K_k=K_0G^k$ (Section~\ref{sec:round}). Lemma~\ref{lem:growth} bounds the weight below the threshold by $\sum_{d_i<B}w_i=O(r^k)$ and the cost-weighted sum over all branches by $\sum_i d_iw_i=O(\sal^k)$. Both estimates still hold if we replace each $w_i$ by $1/K_k$ to count parties. One feasible choice is
\[
 G=21200,\qquad r=0.3453,\qquad \sal=0.972565.
\]
The rates $r$ and $\sal$ exceed $33/99$ and $96/99$, respectively, to absorb projection and rounding losses. A larger $G$ reduces the bounds on normalized counts in \eqref{eq:recur2}--\eqref{eq:recur3} but increases the upper bound on the number of parties. Appendix~\ref{app:rates} verifies by exact arithmetic that these values suffice for both estimates. We make no claim of optimality.

\lead{From the depth to the number of parties}
Since $\sum_{d_i\ge B}w_i\le B^{-1}\sum_i d_iw_i$, both $W_k$ and the number of parties divided by $K_k$ are $O(r^k+\sal^k/B)$. Starting from one party, Proposition~\ref{prop:finite} gives the following bounds.
\begin{center}
\begin{tabular}{@{}lcccc@{}}\toprule
Threshold $B$ & Parties & $\sigma(\Gamma_k)$ & $\sigma(\Gamma_k^*)$ & Quotient\\\midrule
$1$ & $O((G\sal)^k)$ & $\Omega(\sal^{-k})$ & $1$ & $\Omega(\sal^{-k})$\\
$(\sal/r)^k$ & $O((Gr)^k)$ & $\Omega(r^{-k})$ & $O((\sal/r)^k)$ & $\Omega(\sal^{-k})$\\\bottomrule
\end{tabular}
\end{center}
The second choice makes $r^k=\sal^k/B$. It preserves the guaranteed quotient at depth $k$ while reducing the growth factor for the number of parties from $G\sal=20618.378$ to $Gr=7320.36$. With a bound $O(P^k)$, we can take $k=\log_P n+O(1)$ and pad to $n$ parties. The quotient bound uses $\sal^{-k}=\Theta(n^{\log_P(1/\sal)})$. In the second row $B=(\sal/r)^k=\Theta(n^{\beta_*})$. These substitutions give
\begin{equation}\label{eq:constants}
 \alpha_0=\frac{\log(1/\sal)}{\log(G\sal)},\qquad
 \beta_*=\frac{\log(\sal/r)}{\log(Gr)},\qquad
 \alpha_*=\frac{\log(1/\sal)}{\log(Gr)}=(1+\beta_*)\alpha_0 .
\end{equation}
Section~\ref{sec:asym} interpolates between the rows and prescribes the actual dual optimum to within one.

\endgroup
\section{Related Work}\label{sec:prior}

\lead{Duality and exact privacy}
Kaced \cite[Theorem 1 of the preprint]{kaced} showed that the entropy region fails to be closed under polymatroid duality. Csirmaz \cite[Claim 22 and Theorem 21]{cs} used this obstruction to construct an integer almost-entropic rank and then a matroid whose dual is not almost entropic. The resulting access structure on 174 parties separates a relaxation of secret sharing from its dual. Beimel, Farr{\`a}s and Moya \cite[Theorem 1.10 and Section 6.4]{bfm} obtained a separation for statistical secret sharing.

The distinction between a limit of entropy vectors and a sequence of perfect schemes is material. The former may satisfy the privacy and reconstruction equations only in the limit. Kapre \cite[Theorem 1]{kapre} obtained a perfect separation on 175 parties with complexities one and at least $1926/1925$. Peng's realization theorem \cite[Theorem 1.1 and Corollary 1.2]{peng} identifies the perfect optimum with the almost-entropic optimum. In particular, it transfers the earlier almost-entropic separation to perfect sharing. Peng also proved the nine-party separation discussed above. Our duality results concern how the quotient grows.

Bogdanov \cite[Conjectures 1 and 2]{bog} asked whether a dual scheme can always match a given alphabet rate, either allowing the secret alphabet to change or keeping it fixed. A strict gap between the optima rules out both assertions in general. Indeed, some finite scheme on the cheaper side beats the infimum on the other side. The argument does not prescribe a binary secret or a threshold access structure \cite[Conjecture 3]{bog}.

\lead{Ideality and matroids}
Suppose that a connected matroid is represented by vectors over a finite field, one vector for the dealer and one for each party. Applying a uniformly random linear functional to those vectors gives the secret and the shares. Every set of parties spanning the dealer's vector can compute the secret. The joint distribution of the shares of any other set is independent of the secret. This is the finite-field case of the construction in Brickell and Davenport \cite[Theorem 2]{bd}. Csirmaz \cite[Theorem 19]{cs} relates Conjecture~2 to a more general representation question, namely whether entropic matroids are closed under duality.

\lead{Lower bounds for matroid ports}
The V{\'a}mos bounds in \cite{blp} use a non-Shannon inequality of Zhang and Yeung \cite{zy}. Bamiloshin et al.\ \cite[Theorem 5.1]{bbfp} showed that every sparse paving matroid violating Ingleton's inequality has at least eight ports of information ratio at least $9/8$. In a different direction, Farr{\`a}s \cite[Theorem 4.3]{farras} gave a linear scheme of ratio at most $N^{t-2}$ for every $N$-party port of a matroid of rank $t\ge2$. Thus the rank must grow in any family with superpolynomial complexity. Our lower bound allows arbitrary perfect schemes and arbitrary secret lengths.

\lead{Substitution and information inequalities}
Khazaei \cite{kh} studies how share-size vectors behave under reverse substitution. B{\l}asiok et al.\ \cite[Theorem 1 and p.~2]{bl} obtain a superpolynomial lower bound for general structures via composition, alphabet reduction and resampling. We use their theorem to prescribe the dual optimum in Theorem~\ref{thm:trade} and to prove Corollary~\ref{cor:port}. Our amplification uses weighted tests and the exposure argument of Sections~\ref{sec:project}--\ref{sec:save}.

\lead{From polymatroids to ports}
Helgason's expansion \cite{hel} realizes every integer polymatroid on unions of blocks in a matroid. Bonin, Chun and Fife \cite[Theorem 2.1 and the specialization following it]{bcf} give the natural rank formula. Csirmaz \cite[Theorem 12]{cs} explains preservation of almost entropicity by splitting. The quadratic bound on the number of parties in Corollary~\ref{cor:transfer} follows directly by applying the classical expansion to the integer ranks in Csirmaz's 1997 proof \cite[Theorem 3.5]{cs97}.

\lead{Status of the inputs}
We rely on the cited preprint theorems as stated. We use Peng's realization theorem for the dual upper bounds and his partial information bound in Lemma~\ref{lem:test}. Corollary~\ref{cor:port} and the calibration of the dual optimum use the theorem of B{\l}asiok et al., whose authors report a Lean formalization. No formal verification of our results is asserted. Theorem numbers for \cite{cs,bcf,kaced,bfm,mp,bbfp,jk} refer to the linked preprints or author versions.
\section{Preliminaries}\label{sec:pre}
\subsection{Notation}
For a positive integer $n$, let $[n]=\{1,\ldots,n\}$. We denote the indicator of an event $E$ by $\one[E]$ and the support of a random variable $X$ by $\operatorname{supp}(X)$. All logarithms are to base two unless explicitly stated otherwise. We use $r\leftarrow R$ to denote a uniformly random choice of an element of a nonempty finite set $R$. For a tuple $Y=(Y_1,\ldots,Y_n)$ and $A\subseteq[n]$, we denote by $Y_A$ the tuple $(Y_i)_{i\in A}$ and by $Y_{-i}$ the tuple $Y_{[n]\setminus\{i\}}$. When the index set is clear, we use $AB$ for $A\cup B$ and $Ai$ for $A\cup\{i\}$.

\subsection{Access Structures and Secret-Sharing Schemes}\label{sec:schemes}
We follow the notation of Alon, Beimel, and Lasri \cite[Definition 3.2]{abl} and the share-size convention of Beimel, Farr{\`a}s, Lasri, and Nir \cite[Definition 2.2]{bfln}. We consider fully specified access structures and allow secrets of arbitrary length.

\begin{definition}[Access Structures]\label{def:access}
Let $P=\{p_1,\ldots,p_n\}$ be a set of $n$ parties. An \emph{access structure} over $P$ is a collection $\Gamma\subseteq 2^P$ such that $\emptyset\notin\Gamma$, $P\in\Gamma$, and for every $A\in\Gamma$ and $B$ satisfying $A\subseteq B\subseteq P$ we have $B\in\Gamma$. A set $A\subseteq P$ is \emph{authorized} if $A\in\Gamma$ and \emph{unauthorized} otherwise. The \emph{dual access structure} of $\Gamma$ is
\[
    \Gamma^*=\{A\subseteq P : P\setminus A\notin\Gamma\}.
\]
\end{definition}

We identify $p_i$ with its index $i$ whenever convenient. Equivalently, an access structure is a nonconstant monotone Boolean function. For $x\in\{0,1\}^n$, let $I_x=\{p_i:x_i=1\}$. Then $\Gamma(x)=1$ if and only if $I_x\in\Gamma$, and $\Gamma^*(x)=1-\Gamma(\overline{x})$, where $\overline{x}$ is the bitwise complement of $x$. In particular, $(\Gamma^*)^*=\Gamma$.

We denote the collections of minimal authorized sets and maximal unauthorized sets by $\cA(\Gamma)$ and $\cB(\Gamma)$, respectively. We say that $p_i$ is \emph{pivotal} if there exists a set $A\notin\Gamma$ such that $A\cup\{p_i\}\in\Gamma$. We call $A$ a \emph{pivotal context} for $p_i$. Taking the complement of $A\cup\{p_i\}$ gives a pivotal context for $p_i$ in $\Gamma^*$. A party that is never pivotal can be omitted or given a constant share. We call an access structure \emph{connected} if every party is pivotal.

\begin{definition}[Secret-Sharing Schemes]\label{def:scheme}
Let $S$ be a domain of secrets, $R$ a domain of random strings, and $S_i$ a domain of shares for $p_i$, for every $i\in[n]$. These sets are finite and nonempty, and $|S|\ge2$. A \emph{secret-sharing scheme} for $P$ is a mapping
\[
    \Pi:S\times R\longrightarrow S_1\times\cdots\times S_n .
\]
To share $s\in S$, the dealer chooses $r\leftarrow R$, computes
$\Pi(s;r)=(\share_1,\ldots,\share_n)$, and privately sends $\share_i$ to $p_i$ for every $i\in[n]$. For $A\subseteq P$, let $\Pi_A(s;r)=(\share_i)_{p_i\in A}$.

We say that $\Pi$ \emph{realizes} $\Gamma$ if it satisfies the following two requirements.
\begin{description}[leftmargin=0pt,itemindent=0pt,style=unboxed,font=\normalfont\bfseries]
\item[Correctness.] For every $A\in\Gamma$, there exists a reconstruction function
$\Recon_A:\prod_{p_i\in A} S_i\to S$ such that for every $s\in S$ and $r\in R$,
\[
   \Recon_A\bigl(\Pi_A(s;r)\bigr)=s .
\]
\item[Security.] For every $B\subseteq P$ with $B\notin\Gamma$ and every $s_1,s_2\in S$, the distributions of $\Pi_B(s_1;r)$ and $\Pi_B(s_2;r)$, where $r\leftarrow R$, are identical.
\end{description}
\end{definition}

We refer to schemes satisfying Definition~\ref{def:scheme} as \emph{perfect} secret-sharing schemes. In particular, the correctness and security requirements hold exactly for each scheme, even when we consider a sequence of schemes.

\begin{definition}[Information Ratio]\label{def:ratio}
The size of the secret in $\Pi$ is $\log |S|$, the share size of party $p_i$ is $\log |S_i|$, and the share size of $\Pi$ is $\max_{i\in[n]}\log |S_i|$. The \emph{information ratio} of $\Pi$ and the \emph{optimal information ratio} of $\Gamma$ are, respectively,
\[
   \sigma(\Pi)=\frac{\max_{i\in[n]}\log |S_i|}{\log |S|},
   \qquad
   \sigma(\Gamma)=\inf_{\Pi\text{ realizing }\Gamma}\sigma(\Pi).
\]
A scheme $\Pi$ is \emph{ideal} if $\sigma(\Pi)=1$. An access structure is \emph{ideal} if it can be realized by an ideal scheme.
\end{definition}

The infimum in Definition~\ref{def:ratio} ranges over all finite secret domains $S$. In particular, it may equal one even if every scheme has information ratio strictly greater than one. We also refer to $\sigma(\Gamma)$ as the \emph{complexity} of $\Gamma$.

\subsection{Entropy and Information Ratio}\label{sec:entropy}
Let $\secret$ be a random secret with support $S$ and let $Y_i$ denote the random share of party $p_i$ when the dealer shares $\secret$ using independent randomness. We write $\share_i$ for a value of $Y_i$. The two requirements in Definition~\ref{def:scheme} are equivalent to
\begin{equation}\label{eq:access}
 H(\secret\mid Y_A)=
 \begin{cases}
  0 & \text{if } A\in\Gamma,\\
  H(\secret) & \text{if } A\notin\Gamma .
 \end{cases}
\end{equation}
Indeed, the first equality means that $Y_A$ determines $\secret$, and the second means that $Y_A$ and $\secret$ are independent. The full support of the secret and the uniform choice of the random string ensure that these statements hold for all inputs to the sharing algorithm.

We call a tuple $(\secret,Y_1,\ldots,Y_n)$ of discrete random variables satisfying~\eqref{eq:access} with $0<H(\secret)<\infty$ a \emph{perfect realization} of $\Gamma$. Its entropy ratio is $\max_i H(Y_i)/H(\secret)$. For a realization induced by $\Pi$ with a uniform secret, this ratio is at most $\sigma(\Pi)$, since $H(Y_i)\le\log |S_i|$. For any perfect realization and any pivotal context $A$ for $p_i$,
\[
 H(Y_i)\ge I(\secret;Y_i\mid Y_A)
   = H(\secret\mid Y_A)-H(\secret\mid Y_A,Y_i)=H(\secret)
\]
as in \cite[Theorem 3.1]{cs97}. Thus $\sigma(\Gamma)\ge1$. In the next subsection we recall why taking the infimum of the entropy ratio gives the same $\sigma(\Gamma)$ as Definition~\ref{def:ratio}.

\subsection{Polymatroids and Perfect Realization}\label{sec:ranks}

\begin{definition}[Polymatroids]\label{def:poly}
A \emph{polymatroid} on a finite set $E$ is a function $h:2^E\to\mathbb R$ with $h(\emptyset)=0$ such that, for every $A,B\subseteq E$,
\begin{align*}
    h(A)&\le h(B) &&\text{if }A\subseteq B,\\
    h(A)+h(B)&\ge h(A\cap B)+h(A\cup B).
\end{align*}
We call $h$ the rank function and write $h(i)$ for $h(\{i\})$.
\end{definition}

For $A,B,C\subseteq E$, let
\[
 h(A\mid B)=h(AB)-h(B),\qquad I_h(A;B\mid C)=h(A\mid C)-h(A\mid BC).
\]
Both quantities are nonnegative. We write $I_h(A;B)$ for $I_h(A;B\mid\emptyset)$.

\begin{definition}[Entropic and Almost-Entropic Polymatroids]\label{def:entropic}
A rank function $h$ on $E$ is \emph{entropic} if there exist jointly distributed finite random variables $(X_i)_{i\in E}$ such that $h(A)=H(X_A)$ for every $A\subseteq E$. It is \emph{almost entropic} if it is a limit of entropic rank functions on $E$.

An \emph{almost-entropic realization} of $\Gamma$ is an almost-entropic rank function on $\{\secret\}\cup P$ with $h(\secret)>0$ satisfying $h(\secret\mid A)=0$ for every $A\in\Gamma$ and $h(\secret\mid A)=h(\secret)$ for every $A\notin\Gamma$. It is \emph{normalized} if $h(\secret)=1$.
\end{definition}

We also use entropy notation for almost-entropic rank functions. Thus $H(\secret\mid Y_A)$ denotes $h(\secret\mid A)$ even when no joint distribution is specified. The set of almost-entropic ranks is a closed convex cone \cite[Lemma 3]{zy}. In particular, it is closed under finite nonnegative linear combinations. The entropy vector of a tuple of discrete random variables with finite entropies is almost entropic, by truncating the range of each variable \cite[discussion following Corollary 1.2]{peng}.

Conditioning on a tuple $U$ replaces $h$ by $h(\,\cdot\mid U)$. For finite random variables this conditional rank is a convex combination of entropy vectors. The assertion for almost-entropic ranks follows by continuity. Grouping, duplicating, and deleting coordinates also preserve almost entropicity. Each time we condition, we check the rank of the secret and the requirements of~\eqref{eq:access}.

\begin{theorem}[Peng {\cite[Theorem 1.1 and Corollary 1.2]{peng}}]\label{thm:realization}
Let $h$ be a normalized almost-entropic realization of $\Gamma$. For every $\eps>0$ and every sufficiently large integer $\ell$, there exists a perfect secret-sharing scheme realizing $\Gamma$ with secret domain $\{0,1\}^\ell$ such that
\[
   \log |S_i|\le \ell(h(i)+\eps) \qquad\text{for every }i\in[n].
\]
Moreover,
\begin{equation*}
 \sigma(\Gamma)
   = \inf_{(\secret,Y)\,\text{perfect for }\Gamma}
        \frac{\max_i H(Y_i)}{H(\secret)}
   = \min_{h}\max_i h(i),
\end{equation*}
where the minimum is over all normalized almost-entropic realizations of $\Gamma$.
\end{theorem}

We state only the part of Peng's theorem that we use. The bounds on all the shares hold simultaneously. For the correspondence with Definition~\ref{def:scheme}, take $S_i=\operatorname{supp}(Y_i)$ in the scheme given by Peng's theorem. Its probabilities are rational and its secret is uniform. Hence the conditional distributions of the shares given the secret can be sampled using a uniform random string from a common finite set $R$, by taking a common denominator. The equality above is an equality of optimal values. For an individual scheme the entropy ratio can be strictly smaller than its information ratio.

\lead{Attainment at one}
Theorem~\ref{thm:realization} concerns infima. For ideality we also need the following observation. A finite ideal scheme gives entropy ratio one for a uniform secret. Conversely, suppose a perfect realization has entropy ratio one. Discard nonpivotal parties. Every remaining singleton has entropy $s=H(\secret)$ by the pivotal bound. By the Blakley--Kabatianski theorem \cite[Theorem 18]{cs}, the joint entropy function divided by $s$ is a matroid rank.

If every minimal authorized set is a singleton, giving the secret to each remaining party suffices. Otherwise take any minimal authorized set $A$ of size at least two. For $i\in A$, pivotality gives
\[
 s=I(\secret;Y_i\mid Y_{A\setminus\{i\}})\le H(Y_i\mid Y_{A\setminus\{i\}})\le H(Y_i)=s .
\]
Thus the shares in $A$ are mutually independent, and each is determined by the secret and the other shares in $A$. Privacy makes every proper subtuple of these shares independent of the secret. Retain the secret and any two shares in $A$ and fix the other shares in $A$ at values of positive joint probability, as in \cite[Section 6.3]{peng}. The remaining three variables $X,Y,Z$ are pairwise independent with unchanged marginals. Each pair determines the third, so for each possible triple,
\[
 \Pr[X=x]\Pr[Y=y]=\Pr[X=x]\Pr[Z=z]=\Pr[Y=y]\Pr[Z=z].
\]
Every pair of support values occurs. Cancelling the positive factors shows that all marginal atom probabilities are equal. Hence the three supports are finite and have the same size. Each pivotal party belongs to some minimal authorized set. If that set is a singleton, its share is in bijection with the secret. Hence all remaining coordinates are uniform on alphabets of the same size. A basis of the matroid containing the secret consists of independent uniform variables and determines all other coordinates. Given the secret, sampling the other basis variables independently and uniformly therefore gives an ideal scheme in the sense of Definition~\ref{def:scheme}.

\lead{Partial information}
For a finite law the difference in \eqref{eq:partial} is the nominal capacity of Jafari and Khazaei \cite[Eq.~(4.2) and Theorem~6.1]{jk}, who use a positive gap to obtain statistical schemes. Peng obtains perfect schemes from the same gap and allows almost-entropic inputs.

\begin{theorem}[Peng {\cite[Theorem 5.1]{peng}}]\label{thm:partial}
Let $(V,Z_1,\ldots,Z_n)$ be coordinates of an almost-entropic rank function. Let
\begin{equation}\label{eq:partial}
 d_{\Gamma}(V,Z)=\min_{B\in\cB(\Gamma)}H(V\mid Z_B)-
                  \max_{A\in\cA(\Gamma)}H(V\mid Z_A).
\end{equation}
If $d_{\Gamma}(V,Z)>0$, then for every $\eps>0$ and all sufficiently large $\ell$ there is a perfect scheme realizing $\Gamma$ with secret domain $\{0,1\}^\ell$ and
\[
 \frac{\log |S_i|}{\ell}\le\frac{H(Z_i)}{d_{\Gamma}(V,Z)}+\eps
 \qquad\text{for every }i\in[n].
\]
\end{theorem}

\subsection{Principal Extensions}\label{sec:extension}

We use the form of Mat{\'u}{\v s}'s theorem \cite[Theorem 2]{matus} given in \cite[Theorem 9]{cs} and proved in \cite[Eq.~(16)]{peng}.
For an almost-entropic rank and an old tuple $A$, one may adjoin $p$ of weight $u\ge0$ with
\begin{equation}\label{eq:principal}
 H(p\mid C)=\min\{u,H(A\mid C)\}
\end{equation}
for every set $C$ of old indices, keeping the rank almost entropic. For a tuple, first append its joint variable as one coordinate. Two consequences used below are worth spelling out.

First, extend on $Y_i$ with $u=H(Y_i\mid \secret,Y_{-i})$ and condition on $p$. For a set containing $i$ its rank drops by $u$, and for every set omitting $i$ it stays unchanged. This follows by writing $H(C\mid p)=H(C)+H(p\mid C)-H(p)$. Thus all secret increments and the other private increments are unchanged. Applying this operation to all shares is called tightening. The same operation is available with no secret coordinate.

Second, successive extensions on the original coordinates $i$ of a rank $f$ with weights $u_i$, followed by deletion of the originals, give the rank
\begin{equation}\label{eq:cap}
 A\longmapsto \min_{T\subseteq A}\left(f(T)+\sum_{i\in A\setminus T}u_i\right).
\end{equation}
Indeed \eqref{eq:principal} gives two choices at each replacement, keeping the original in the rank or paying $u_i$.

\subsection{Matroid Ports and the Natural Matroid}
\begin{definition}[Matroids and Matroid Ports]\label{def:ports}
A \emph{matroid} $M$ on a finite set $U$ is given by an integer-valued polymatroid rank function $r$ on $U$ such that $r(i)\le1$ for every $i\in U$. Let $U=P\cup\{o\}$, where $o\notin P$, $r(o)=1$, and $r(o\mid P)=0$. The \emph{port} of $M$ at $o$ is the access structure
\[
   \Gamma=\{A\subseteq P:r(o\mid A)=0\}.
\]
The point $o$ corresponds to the dealer and the points of $P$ correspond to the parties.
\end{definition}

The rank function of the dual matroid $M^*$ is $r^*(T)=|T|+r(U\setminus T)-r(U)$. Thus $r^*(o\mid A)=1-r(o\mid P\setminus A)$ for every $A\subseteq P$, and the port of $M^*$ at $o$ is $\Gamma^*$.

For an integer polymatroid $f$ on $E$ with positive singleton ranks, replace each $i$ by a disjoint block $U_i$ of $f(i)$ points. For $A\subseteq E$ put $U_A=\bigcup_{i\in A}U_i$. The natural matroid has rank
\begin{equation}\label{eq:natural}
 r(T)=\min_{A\subseteq E}\bigl(f(A)+|T\setminus U_A|\bigr),\qquad
 r(U_A)=f(A).
\end{equation}
This is Helgason's construction \cite{hel}. The rank formula follows by applying McDiarmid's theorem \cite{mcd}, stated in \cite[Theorem 2.1 and Eq.~(2.1)]{bcf}, to the lattice of unions $U_A$ with values $f(A)$. For almost-entropic $f$ the expansion is almost entropic by Csirmaz \cite[Lemma 10 and Theorem 12(a,b)]{cs}. To identify the construction explicitly, the split in that lemma gives the smaller of the rank with the old element and the rank without it plus the weight of the selected part. Iterating within the block makes that weight the number of selected points, and iterating over the blocks gives \eqref{eq:natural}. We compute dual ranks directly, since \cite[Theorem~12(c)]{cs} requires tightness.

\subsection{Information Inequalities and Conditional Copies}
We use the chain rule, submodularity and the following five-variable inequality of Makarychev, Makarychev, Romashchenko and Vereshchagin \cite[Theorem 1, $n=2$]{mmrv}, also \cite[Eq.~(1) and Theorem 24]{cs}. For any almost-entropic rank $f$ on $a,b,c,d,e$,
\begin{equation}\label{eq:mmrv}
 \mathcal L(f)=
 I_f(a;b\mid c)+I_f(b;c\mid a)+I_f(c;a\mid b)
 +I_f(b;c\mid d)+I_f(b;c\mid e)+I_f(d;e)-I_f(b;c)\ge0.
\end{equation}
The substitution in the original theorem is $(u,v,z,x_1,x_2)=(b,c,a,d,e)$. Continuity and conditioning justify its use on conditional ranks.

For clarity, the conditional-copy operation of Zhang and Yeung \cite{zy}, in the formulation of Dougherty, Freiling and Zeger \cite[Lemma 2]{dfz}, extends a finite law of $(A,B,C,D)$ by $R$ so that $(A,B,R)$ has the law of $(A,B,C)$ and $I(R;C,D\mid A,B)=0$. One draws $R$ afresh from the conditional law of $C$ given $(A,B)$. This is the resampling operation referred to in \cite[p.~2]{bl}. We invoke that lower bound directly. The copies of an access structure in our own proof occupy disjoint sets of parties. Their shares can have arbitrary joint dependence. The random selections in Sections~\ref{sec:project} and \ref{sec:save} are external choices of indices, never additional independence hypotheses on shares.

\subsection{Composition of Secret-Sharing Schemes}\label{sec:comp}
\begin{definition}[Composition of Access Structures]\label{def:composition}
Let $\Gamma$ be an access structure over $\{p_1,\ldots,p_n\}$, and for $i\in[n]$ let $\Gamma_{\mathrm{in},i}$ be an access structure over $P_i$, where the sets $P_1,\ldots,P_n$ are pairwise disjoint. Their composition $\Gamma[(\Gamma_{\mathrm{in},i})_i]$ is the access structure over $\bigcup_i P_i$ defined by
\[
 A\in\Gamma[(\Gamma_{\mathrm{in},i})_i]
 \quad\Longleftrightarrow\quad
 \{p_i:A\cap P_i\in\Gamma_{\mathrm{in},i}\}\in\Gamma.
\]
We say that $A$ activates $p_i$ if $A\cap P_i\in\Gamma_{\mathrm{in},i}$.
\end{definition}

We also refer to composition as substitution. Taking complements in the definition gives
\begin{equation}\label{eq:composition}
 \bigl(\Gamma[(\Gamma_{\mathrm{in},i})_i]\bigr)^*=\Gamma^*[(\Gamma_{\mathrm{in},i}^*)_i].
\end{equation}
In particular, the dual of an OR is an AND of the duals.

\lead{Restrictions}
Fixing some inputs of $\Gamma$ to zero or one cannot increase the optimal information ratio, provided that the restricted function is nonconstant. To see this, start with a normalized almost-entropic realization of $\Gamma$. Condition on the shares of the parties whose inputs are fixed to one and delete all the fixed coordinates. The parties on which we condition form an unauthorized set, so the secret still has rank one. Each remaining share has rank at most its original rank. The claim now follows from Theorem~\ref{thm:realization}.

\lead{Sharing for an OR or an AND}
For access structures on disjoint sets of parties, we can recover either input of an OR or an AND by fixing the other input. Thus the optimal information ratio is at least the larger of the two optimal information ratios. For the upper bound, Theorem~\ref{thm:realization} supplies schemes approaching the branch optima at the same bit length. Apply the formula construction of Benaloh and Leichter \cite[Theorem 2]{benlei}. For an OR, share the same string independently in each branch. For an AND, split the string additively into uniform pieces with prescribed sum and share the pieces with independent coins. Any proper subtuple of the pieces has a distribution independent of the input. Unauthorized branch views have laws independent of their inputs. These two facts give joint privacy, and the prescribed sets recover. Consequently, for disjoint branches,
\[
  \sigma(\Gamma_1\lor\Gamma_2)=\sigma(\Gamma_1\land\Gamma_2)
     =\max\{\sigma(\Gamma_1),\sigma(\Gamma_2)\}.
\]
The construction also works for overlapping branches. A party then receives the tuple of its branch shares, whose sizes add.

\lead{Composing schemes}
We say that $(b_i)_{i\in[n]}$ gives \emph{simultaneous asymptotic bounds} on the share sizes of $\Gamma$ if for every $\eps>0$ and every sufficiently large $\ell$ there is a perfect scheme for $\ell$-bit secrets realizing $\Gamma$ in which $\log|S_i|\le(b_i+\eps)\ell$ for all $i\in[n]$. We sometimes refer to $b_i$ as the cost of party $p_i$.

Suppose that the cost of a party in the outer scheme is at most $a$ and the costs in the corresponding inner scheme are at most $(b_j)_j$. The dealer encodes the outer share injectively as a bit string and shares it using the inner scheme. The resulting costs are at most $(ab_j)_j$. The security requirement in Definition~\ref{def:scheme} holds for every two secrets, so the encoded share may be nonuniform. Given the outer shares, use independent coins in the inner schemes. The observed law then depends only on the activated outer shares. Theorem~\ref{thm:realization} permits every sufficiently large length at each node. For fixed positive slack one may pad to the planned upper length, with rounding by at most one bit per step, and send the slack to zero after composing the fixed tree. The same argument allows increasing the number of parties by replacing a pivotal party with an OR of copies, preserving both complexities by restriction and \eqref{eq:composition}.
\clearpage
\section{A Weighted Inequality for Two Access Structures}\label{sec:seed}
The base of the amplification is a pair of related access structures, called gates. The distinguished parties $W$ and $X$ will be used to project a large structure onto a smaller one. We need bounds on individual share sizes as well as their weighted sum.

\begin{proposition}[Two gates]\label{prop:gates}
There are gates $\Gamma_{\mathrm{sep}}$ and $\Gamma_{\mathrm{grp}}$ with nonnegative weights $c_j$ and positive integer factors $b_j\le11$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every almost-entropic realization of a gate satisfies $H(\secret)\le\sum_j c_j H(Y_j)$. Its dual admits simultaneous asymptotic log-support costs at most $b_j$.
\item Every minimal authorized set contains at least one of the two distinguished parties $W,X$, both of factor one. Each gate has an order with 55 final positions, each pivotal over a subset of earlier positions.
\item The active positions are $W,X$ and the parties in groups $b,c,e$. The position $X$ is active even though its weight is zero. All inactive positions have weight zero. The following are exact totals.
\end{enumerate}
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}\toprule
Gate& Size & Active & $\sum c_j$ & $\sum c_j b_j$ & $\sum b_j$ & $\sum_{\rm active} b_j$\\\midrule
Separate &104&55&$96/99$&$96/99$&104&55\\
Grouped  &71&22&$33/99$&$96/99$&104&55\\\bottomrule
\end{tabular}
\end{center}
In particular $\sigma(\Gamma_{\mathrm{sep}})\ge99/96$ and $\sigma(\Gamma_{\mathrm{sep}}^*)=1$.
\end{proposition}

\subsection{The Rank and the Two Distinguished Points}
We follow the integer-rank approach of \cite[Claim 22]{cs} with different rank data. Write $E=\{a,b,c,d,e\}$ and identify its subsets with bit masks using values $1,2,4,8,16$, respectively. Define $h$ by the first two rows below, put $n_i=h(i)$ and set
\[
 p(A)=h(E\setminus A)-h(E)+\sum_{i\in A} n_i .
\]
The last two rows give $p$ for checking the tests for authorized sets.
\begin{center}
\small\setlength{\tabcolsep}{3.9pt}
\begin{tabular}{@{}l*{16}{r}@{}}\toprule
$T$&0&1&2&3&4&5&6&7&8&9&10&11&12&13&14&15\\\midrule
$h(T)$&0&21&14&35&21&42&35&56&28&40&36&48&40&49&48&56\\
$h(16+T)$&18&39&32&47&39&49&47&56&46&51&51&56&51&56&56&56\\\midrule
$p(T)$&0&21&14&30&21&37&30&46&28&40&35&46&40&46&46&46\\
$p(16+T)$&18&31&25&37&31&40&37&46&46&46&46&46&46&46&46&46\\\bottomrule
\end{tabular}
\end{center}
\begin{lemma}\label{lem:certificate}
The rank $h$ is almost entropic. Its dual expression satisfies $\mathcal L(p)=-3$.
\end{lemma}
\begin{proof}
Appendix~\ref{app:seed} gives a finite certificate of almost entropicity using six probability laws, four common random variables and principal extensions. The second assertion follows by substitution in \eqref{eq:mmrv}.
\end{proof}

Put $r_T(A)=\one[A\cap T\ne\varnothing]$. This is the rank of one independent bit assigned to precisely the coordinates in $T$. Add a private unit at $b$ and at $c$, obtaining $\wt h=h+r_{\{b\}}+r_{\{c\}}$. Its natural matroid $M$ has blocks $U_i$ of sizes $(21,15,22,28,18)$ and rank 58. Mark one point $W$ of $U_b$ and one point $X$ of $U_c$. The remaining points, called ordinary, have counts $(21,14,21,28,18)$. Put $U=U_E$ and $D=M^*$. Using \eqref{eq:natural} in the dual rank formula and complementing the minimizing index gives
\begin{equation}\label{eq:dualrank}
 r_D(T)=\min_{A\subseteq E}\{p(A)+|T\setminus U_A|\}.
\end{equation}
Indeed $\wt h(E\setminus A)-\wt h(E)+|U_A|=p(A)$. The private units cancel. This calculation avoids any tightness assumption on $\wt h$.

Extend $M$ by a dealer $o$ of weight one on the pair $WX$ by \eqref{eq:principal}. Its increment on $T\subseteq U$ is $\min\{1,r_M(WX\mid T)\}$, which is zero or one. It is one on the empty set and zero on $U$. Define $\Gamma_{\mathrm{sep}}^*$ to be this port. By Lemma~\ref{lem:certificate}, the splitting theorem and the principal extension theorem the extended rank is almost entropic. The dealer and each party have rank one. It satisfies \eqref{eq:access} for the port, so Peng's Theorem 1.1 gives simultaneous perfect log-support costs approaching one from above. The pivotal lower bound gives $\sigma(\Gamma_{\mathrm{sep}}^*)=1$. We have used a limiting entropy vector and do not obtain a finite law of ratio one from this step.

The hard side $\Gamma_{\mathrm{sep}}$ has no authorized ordinary set, since its complement contains $WX$. For ordinary $T$ and $j\in\{W,X\}$,
\begin{equation}\label{eq:test}
 Tj\in\Gamma_{\mathrm{sep}}\quad\Longleftrightarrow\quad r_D(Tj)=r_D(T).
\end{equation}
Indeed the complement of $Tj$ contains the other distinguished point, so its dealer increment equals $r_M(U\setminus T)-r_M(U\setminus(Tj))$. This is one exactly when the dual increment of $j$ is zero.

For $\Gamma_{\mathrm{grp}}$ replace each indicated block of ordinary points by one party. A set of parties is authorized if the union of their blocks is authorized in $\Gamma_{\mathrm{sep}}$. The superscript in parentheses denotes multiplicity.
\begin{center}
\begin{tabular}{@{}lccccc@{}}\toprule
Ordinary group & $a$ & $b$ & $c$ & $d$ & $e$\\\midrule
Block sizes & $1^{(21)}$ & $1,2,4,7$ & $1^{(5)},5,11$ & $1^{(28)}$ & $1^{(7)},4,7$\\\bottomrule
\end{tabular}
\end{center}
Keep $W,X$ separate. The factor $b_j$ is the number of underlying points of party $j$, one throughout in the separate gate. Taking unions of blocks commutes with complementation. The dual upper bound $b_j$ therefore follows by giving each party its tuple of dual shares. Equations~\eqref{eq:dualrank}--\eqref{eq:test} apply to unions of blocks.

\subsection{Extracting a Weighted Inequality After Grouping}\label{sec:tests}
For $A\subseteq E$, let $Y_A$ denote the tuple of all ordinary shares in the groups indexed by $A$. Write $Y_g$ for a single group. Use $W,X$ also for the distinguished shares. For either gate, let $s=H(\secret)$ and $f(A)=H(Y_A\mid W)$ in an arbitrary almost-entropic realization. An expansion of \eqref{eq:mmrv} gives
\begin{align}
0\le \mathcal L(f)={}&4f(b)+f(c)+f(e)
 -I_f(a;b)-3I_f(b;c)-I_f(b;d)-I_f(b;e)\notag\\
 &-2f(b\mid ac)-f(c\mid ab)-f(b\mid cd)-f(b\mid ce)-f(e\mid d).
 \label{eq:expanded}
\end{align}
Each subtracted term will be bounded below by testing a sequence of sets. This is necessary because a scheme on the grouped gate need not supply shares for partial blocks.

\begin{lemma}[A chain of sets]\label{lem:chain}
Fix a distinguished share $j$, a prefix $P$ and an ordered list of distinct ordinary unit shares $z_1,\ldots,z_m$. Write $C_t=(j,P,z_1,\ldots,z_t)$. Suppose that for every $0\le t<m$ there is a subtuple $T_t$ of a target group $Y_g$ such that $(C_t,T_t)$ is unauthorized and both $(C_t,T_t,z_{t+1})$ and $(C_t,Y_g)$ are authorized. Then $I(Y_g;z_1\cdots z_m\mid j,P)\ge ms$.
\end{lemma}
\begin{proof}
Since $T_t$ is part of $Y_g$, the chain rule gives
\[
 I(Y_g;z_{t+1}\mid C_t)\ge I(Y_g;z_{t+1}\mid C_t,T_t)\ge H(\secret\mid C_t,T_t)=s.
\]
For the second inequality, in the conditional rank both arguments determine $\secret$. Adjoining $\secret$ to the first costs zero and retaining only $\secret$ there gives the bound. Sum over $t$.
\end{proof}

In the table below an unadorned letter in the prefix denotes its entire ordinary group. A number in parentheses is a total count of underlying points. A power in the list denotes that many distinct singleton parties, disjoint from the prefix. At step $t$ choose $T_t$ of size $q-t$ in underlying points. The subsets of the target need not be nested.
\begin{center}
\small
\begin{tabular}{@{}ccclrrl@{}}\toprule
$j$&$g$&Prefix&List&$q$&$\xi$&Consequence\\\midrule
$W$&$b$&$a(16)$&$a^5$&13&0&$I_f(b;a)\ge5s$\\
$W$&$b$&$c(16)$&$c^5$&13&0&$I_f(b;c)\ge5s$\\
$W$&$b$&$d(21)$&$d^7$&13&0&$I_f(b;d)\ge7s$\\
$W$&$b$&$e(11)$&$e^7$&13&0&$I_f(b;e)\ge7s$\\\midrule
$W$&$b$&$ac$&$d^9$&8&$-5$&$f(b\mid ac)\ge9s$\\
$W$&$b$&$cd$&$e^6$&5&$-9$&$f(b\mid cd)\ge6s$\\
$W$&$b$&$ce,d(9)$&$d^6$&5&$-8$&$f(b\mid ce)\ge6s$\\
$X$&$c$&$ab$&$d^{16}$&15&$-5$&$H(Y_c\mid X,Y_{ab})\ge16s$\\
$W$&$e$&$d$&$a^{12}c^5b$&17&0&$f(e\mid d)\ge18s$\\\bottomrule
\end{tabular}
\end{center}

Here are details of the finite tests. Each of the three grouped target lists has every subset sum between zero and its total. In increasing order each new size is at most one plus the sum of its predecessors. Prefixes $c(16)$ and $e(11)$ use $5+11$ and $4+7$, leaving the required singleton lists. For ordinary counts $x$ and $u=b$ if $j=W$, $u=c$ if $j=X$, compute
\[
 M_v(x)=\min_{\substack{A\subseteq E\\ \one[u\in A]=v}}
       \left(p(A)-\sum_{i\in A}x_i\right)\qquad(v=0,1).
\]
By integrality and \eqref{eq:dualrank}, $j$ gives recovery precisely when $M_1\le M_0$. In each row the two minima with target size $q-t$ are $(\xi,\xi+1)$ before the next unit and $(\xi,\xi)$ after it. Replacing the target by its whole group before adding the unit also gives $M_1\le M_0$. These are finite comparisons with the displayed $p$ table. To reproduce them, start $x$ at the prefix vector. For each successive letter $v$ at index $t$ starting at zero, evaluate the pair on $x+(q-t)e_g$, on $x+(q-t)e_g+e_v$ and on $x+n_g e_g$, then increment $x$ by $e_v$. Here $e_i$ is the coordinate vector. The first comparison in row one, for example, uses $(16,13,0,0,0)$ and gives $(0,1)$. These comparisons hold at all 79 steps in each partition.

For the first four rows apply Lemma~\ref{lem:chain} and restore the prefix to the second argument. For the remaining rows use that mutual information is bounded by the first conditional entropy and remove extra conditioning. To change the conditioning in the eighth row, observe that all ordinary shares are unauthorized together and recover with $W$ by \eqref{eq:test}. Thus $H(W\mid Y_E)\ge I(\secret;W\mid Y_E)=s$, and
\begin{align*}
 f(c\mid ab)&=H(Y_c\mid Y_{ab})-H(W\mid Y_{ab})+H(W\mid Y_{abc})\\
 &\ge H(Y_c\mid X,Y_{ab})-H(W)+H(W\mid Y_E)\ge 17s-H(W).
\end{align*}
The nine lower bounds for the subtracted terms in \eqref{eq:expanded} sum to
$(5+15+7+7+18+6+6+17+18)s-H(W)=99s-H(W)$.
Subadditivity therefore yields, with the sums over actual parties,
\begin{equation}\label{eq:seed}
 99s\le H(W)+4\sum_{j\in b}H(Y_j)+\sum_{j\in c\cup e}H(Y_j).
\end{equation}
Divide by 99 to define $c_j$, setting all omitted coefficients to zero. In the grouped version $1+4\cdot4+7+9=33$ while $1+4\cdot14+21+18=96$ after weighting by block sizes. The separate version gives 96 in both counts.

\subsection{An Order with 55 Pivotal Positions}\label{sec:order}
Choose an ordinary set $T$ of counts $(9,9,16,0,11)$ using $2+7$ in $b$, $5+11$ in $c$ and $4+7$ in $e$. Start the order with $T$ and the size-four block of $b$. In the separate gate take the identical underlying points. This initial set includes every nonsingleton block. For every nonempty $A\subseteq E$ the count of $T$ in $U_A$ is at most $p(A)-1$ by the table. Therefore $r_D(T)=45$ and adding any one further point gives rank 46, the full rank of $D$.

Place $W$ and then $X$ next, each with the initial set as a pivotal context by \eqref{eq:test}. The remaining $102-49=53$ ordinary points are singleton parties. Place them in any fixed order. Each has pivotal context $TW$, since $TW$ is unauthorized and $W$ is in the closure of $T$ with any of those points added. A pivotal context need only be a subset of earlier positions. It need not equal the entire earlier set. This verifies the order and completes the proof of Proposition~\ref{prop:gates}.\hfill$\square$
\section{Amplification by Substitution}\label{sec:project}
We now describe one round of the construction. The main issue is to transfer an inequality valid for every realization of the outer structure to an inequality involving the individual shares in a realization of the substituted structure.

\subsection{Two Forms of a Weighted Bound}
\begin{lemma}[An unconditional test with prescribed coefficients]\label{lem:test}
For either gate $\Gamma$ with the weights $c$ in \eqref{eq:seed} there exist probability measures $\mu$ on its minimal authorized sets and $\nu$ on its maximal unauthorized sets such that, for all almost-entropic inputs $V,Z$,
\begin{equation}\label{eq:uncond}
 \E_{A\sim\mu} I(V;Z_A)-\E_{B\sim\nu} I(V;Z_B)
       \le \sum_j c_j H(Z_j).
\end{equation}
\end{lemma}
\begin{proof}
Use the separation argument of \cite[Corollary 5.2]{peng}, here keeping the cost vector fixed. For $d=d_{\Gamma}(V,Z)>0$, Peng's Theorem 5.1 and \eqref{eq:seed} give
$1\le\sum_jc_j(H(Z_j)/d+\eps)$ for every $\eps>0$.
Hence $d\le\sum_jc_jH(Z_j)$, which is immediate also for $d\le0$. The arrays
\[
 \left(H(V\mid Z_B)-H(V\mid Z_A)-\sum_jc_jH(Z_j)\right)_{A,B}
\]
form a convex cone, as a linear image of the almost-entropic cone. No such array is strictly positive throughout, by \eqref{eq:partial}. Separating this cone from the open positive orthant gives a nonzero nonnegative vector with nonpositive scalar product against every array. Normalize it to have sum one and take its two marginals. This gives \eqref{eq:uncond}.
\end{proof}

Choose a distinguished pivot $\pi(A)\in A\cap\{W,X\}$ by a fixed rule. Write $\lambda$ for its law under $\mu$. Thus $\sum_j\lambda_j=\sum_j b_j\lambda_j=1$. The set $A\setminus\{\pi(A)\}$ is unauthorized by minimality.

\begin{lemma}[Tightened inequality]\label{lem:tight}
Suppose all almost-entropic realizations of $\Gamma$ satisfy
\begin{equation}\label{eq:ind}
 L H(\secret)\le\sum_i w_i H(Y_i),\qquad L>0,\quad w_i\ge0.
\end{equation}
Then all of them satisfy
\begin{equation}\label{eq:tight}
 L H(\secret)\le\sum_i w_i I(Y_i;\secret,Y_{-i}).
\end{equation}
Here $Y_{-i}$ denotes all shares except $Y_i$.
\end{lemma}
\begin{proof}
Tighten every share as in Section~\ref{sec:extension}. No secret increment changes. The final singleton rank of $i$ is $H(Y_i)-H(Y_i\mid \secret,Y_{-i})$ in the original rank. Apply \eqref{eq:ind} to the tightened realization.
\end{proof}

\subsection{The Recursive Construction and Its Parameters}\label{sec:round}
Start with a structure $\Gamma_0$ satisfying \eqref{eq:ind} with $\sum_i w_i=1$. For Theorem~\ref{thm:unit} this is a single party and $L=1$. The value $L$ stays fixed. We inductively maintain \eqref{eq:ind} at every level. Use the scale $K_l=K_0G^l$ of Section~\ref{sec:strategy} with $K_0\ge\max(10^6,n(\Gamma_0))$, where $n(\Gamma)$ denotes the number of parties of $\Gamma$. Initially all parties are active. Each has label $d_i=1$. Labels bound the products of the dual costs encountered so far.

At level $l$ put $W_l=\sum_iw_i$ and $T_l=\ceil{K_l W_l}$. Write $T=T_l$ within a round. For each active party $i$ replace it by the OR of $m_i$ disjoint copies of a gate $\Gamma^{(i)}$ with
\begin{equation}\label{eq:m}
 \gamma=1.05,\qquad m_i=7+\ceil{\gamma T w_i/W_l}.
\end{equation}
For the unit-cost construction always take the separate gate. More generally choose a threshold $B\ge1$ once for the whole tree. Take the grouped gate when $d_i<B$, and the separate gate otherwise. For $B=1$ this reproduces the unit-cost construction. A child in position $x$ has label $d_i b_x$ in every copy. Use the active positions of Proposition~\ref{prop:gates}. Children in $a,d$ wait for one round with coefficient zero. A waiting party is left unchanged in the next substitution, retains its label and becomes active again. This defines $\Gamma_{l+1}$ once the weights at level $l$ are known. We fix one choice of the measures from Lemma~\ref{lem:test} for each gate throughout the recursion. The proof is existential and requires no algorithm for finding these measures. The weight update is given in \eqref{eq:update}. In particular, an active position may have zero weight.

\subsection{The Projection and the First Entropy Bound}
Fix an arbitrary almost-entropic realization of $\Gamma_{l+1}$ of secret rank $s$. Denote by $X_{ij,C}$ the shares on positions $C$ of copy $j$ at active parent $i$. In this section $c_i,\lambda_i,\mu_i,\nu_i$ refer to the vectors and laws for its gate. Write
\[
 e_{i,x}=\frac1{m_i}\sum_{j=1}^{m_i}H(X_{ij,\{x\}}).
\]
Independently for each active $i$ take a uniform permutation $\tau_i$ of the copies and reserve its last entry $j_i^*$. Draw $A_i\sim\mu_i$ and, independently, $B_{ij}\sim\nu_i$ for all $j$. Put
\begin{align*}
 Y_i&=X_{i j_i^*,\{\pi(A_i)\}}, &
 U_i&=X_{i j_i^*, A_i\setminus\{\pi(A_i)\}},&
 Q_{ij}&=X_{ij,B_{ij}} .
\end{align*}
For a waiting party take its unchanged share as $Y_i$ and set $U_i$ empty. Write $Y=(Y_i)_i$, $U=(U_i)_i$. All expectations average entropies of fixed subtuples over external choices. They never insert the randomness of these choices into the entropy vector.

Take $T$ independent draws of an outer index with probabilities $w_i/W_l$, independently of the permutations and gate choices. Let $N_i(t)$ be its count through draw $t$. Waiting indices have probability zero. Let $Z_t$ collect, for each active $i$, the tuples $Q_{ij}$ of shares of the unauthorized sets $B_{ij}$ at the first $\min(N_i(t),m_i-1)$ positions of $\tau_i$. Define
\begin{equation}\label{eq:overflow}
 u_i=\frac{W_l}{T}\E\bigl(N_i(T)-m_i+1\bigr)_+,\qquad
 \Psi_l=\E H(Y\mid U),
\end{equation}
where $x_+=\max(x,0)$. We have $0\le u_i\le w_i$.

\begin{lemma}[Projection bound]\label{lem:proj}
If $\Gamma_l$ satisfies \eqref{eq:ind}, then
\begin{equation}\label{eq:project}
 Ls\le \sum_{i\ {\rm active}}
   \bigl[(w_i-u_i)c_i+u_i\lambda_i\bigr]\cdot e_i+\frac{\Psi_l}{K_l}.
\end{equation}
\end{lemma}
\begin{proof}
For each fixed choice, the view $Z_t,U$ activates no block. Even in a single OR, every revealed copy is unauthorized and the reserved one lacks its pivot. Adding $Y_C$ activates precisely the outer indices in $C$. Consequently $(\secret,Y)$ conditioned on $Z_t,U$ realizes $\Gamma_l$ with secret rank $s$. Lemma~\ref{lem:tight}, with $V_i=(\secret,Y_{-i})$, gives
\begin{equation}\label{eq:condouter}
 Ls\le\sum_iw_i\E I(Y_i;V_i\mid Z_t,U).
\end{equation}

Fix the index draw history through $t$. For active $i$ write $C_i=(Z_t,U_{-i})$. The chain rule gives
\begin{align*}
 \E I(Y_i;V_i\mid Z_t,U)
 &=\E\!\left[I(X_{i j_i^*,A_i};V_i\mid C_i)-I(U_i;V_i\mid C_i)\right]\\
 &\le c_i\cdot e_i+
 \E\!\left[I(Q_{i j_i^*};V_i\mid C_i)-I(U_i;V_i\mid C_i)\right].
\end{align*}
For the inequality, hold the permutation and the other choices fixed and apply Lemma~\ref{lem:test} in the rank conditioned on $C_i$. Neither $A_i$ nor $B_{i j_i^*}$ is used by $C_i,V_i$. Bound the conditional singleton ranks by unconditional ones and average the uniform reserved index.

Suppose $N_i(t)<m_i-1$ and put $j=\tau_i(N_i(t)+1)$. Transposing slots $N_i(t)+1$ and $m_i$ preserves the uniform permutation law and fixes the revealed prefix, $C_i$ and $V_i$. Hence
$\E I(Q_{i j_i^*};V_i\mid C_i)=\E I(Q_{ij};V_i\mid C_i)$.
Make this substitution only in the positive expectation. Keep $U_i$ in its original reserve in the negative expectation. This use of symmetry is an equality of averages over the external permutations and requires no symmetry of the shares. The chain rule now gives the pointwise comparison
\begin{align*}
 I(Q_{ij};V_i\mid C_i)-I(U_i;V_i\mid C_i)
 &= I(Q_{ij};V_i\mid C_i,U_i)-I(U_i;V_i\mid C_i,Q_{ij})\\
 &\le I(Q_{ij};\secret,Y\mid Z_t,U).
\end{align*}
This last term is the drop in $\Phi_t=H(\secret,Y\mid Z_t,U)$ on drawing $i$. If $N_i(t)\ge m_i-1$, the drop is zero. In that case use $\E I(Y_i;V_i\mid Z_t,U)\le\E H(Y_i)=\lambda_i\cdot e_i$ directly. Exhaustion depends only on the index history.

Average \eqref{eq:condouter} over $0\le t<T$. Independence of the next draw gives the total coefficient of exhausted draws of $i$ as
\[
 \frac{w_i}{T}\sum_{t=0}^{T-1}\Pp[N_i(t)\ge m_i-1]
 =\frac{W_l}{T}\E(N_i(T)-m_i+1)_+=u_i .
\]
The remaining drops telescope to $(W_l/T)\E(\Phi_0-\Phi_T)$. Full activation by $Y,U$ gives $\E\Phi_0=\E H(Y\mid U)=\Psi_l$. Since $\Phi_T\ge0$ and $W_l/T\le1/K_l$, this proves \eqref{eq:project}.
\end{proof}

\section{Bounding the Joint Entropy Using the Previous Round}\label{sec:save}
Subadditivity alone would bound $\Psi_l$ by the sum of the projected share ranks. We improve this by applying the outer inequality from level $l-1$ to many projections of $\Gamma_l$. All 55 pivotal positions found in Section~\ref{sec:order} can be used in the same entropy chain.

\begin{lemma}[Random order bound]\label{lem:saving}
Let $l\ge1$, assume \eqref{eq:ind} for $\Gamma_{l-1}$, and consider any almost-entropic realization $(\secret,Y)$ of $\Gamma_l$ with secret rank $s$. In this lemma the parents $i$, weights $w_i$ and counts $m_i$ refer to level $l-1$. In one fixed copy for each active parent let $R_i$ be its share at position $W$. Then
\begin{equation}\label{eq:saving}
 H(Y)\le\sum_{j} H(Y_j)
       +55\sum_{i\ {\rm active\ at}\ l-1} H(R_i)
       -55\gamma K_{l-1}Ls .
\end{equation}
The first sum runs over the parties of $\Gamma_l$.
\end{lemma}
\begin{proof}
\setlength{\abovedisplayskip}{7pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 1pt}
Expose the entire reserve copy at each active parent of $\Gamma_{l-1}$, the unchanged shares of all waiting parents of $\Gamma_{l-1}$ and the initial sets of Section~\ref{sec:order} in all nonreserved copies. This activates every parent and determines $\secret$. Expose the remaining 55 positions in order, one position at a time across all nonreserved copies. We show a saving of at least $\gamma K_{l-1}Ls-\sum_iH(R_i)$ per position.

Fix a position. Write $\mathcal D$ for the tuple already exposed and $Z_{ij}$ for the current targets at $i$, where $1\le j\le M_i=m_i-1$. For each target and each $R_i$ fix a pivotal context in its own gate contained in $\mathcal D$. Expose targets in increasing order of independent uniform priorities in $[0,1]$. For $t\in[0,1]$, let $A$ include each target independently with probability $t$ and write $A_i$ for its part at $i$ and $A_{-i}=A\setminus A_i$ for the other targets in $A$. Define
\[
 h_i=\frac1{M_i}\sum_j H(Z_{ij}),\qquad
 e_i(t)=\frac1{M_i}\sum_j\E_A H(Z_{ij}\mid \mathcal D,Z_{A\setminus\{(i,j)\}}).
\]
Given priority $t$ for target $(i,j)$, its predecessors have the law of $A\setminus\{(i,j)\}$. The targets at $i$ thus contribute $M_i\int_0^1 e_i(t)\dd t$ in expectation.

For fixed $t$ and $A$, select a uniform target from each nonempty $A_i$, independently given the sets, using $R_i$ when $A_i$ is empty. Write $J_i$ for this share, or the unchanged share at a waiting parent. Let $C$ be the union of the chosen pivotal contexts at active parents. It contains no waiting share and uses only the selected copy at each active parent. Each parent is activated exactly when its selected share is added. Thus for every set $B$ of parents,
\[
 H(\secret\mid C,J_B)=s\,\one[B\notin \Gamma_{l-1}].
\]
In particular, $H(\secret\mid C)=s$. Only $C$ is contracted here. The larger tuple $\mathcal D$ already determines $\secret$.

Put $q_i=1-(1-t)^{M_i}$. Applying \eqref{eq:tight} at level $l-1$ and averaging gives
\begin{equation}\label{eq:prior}
 Ls\le\sum_{i\ {\rm active}} w_i
   \left[q_i h_i+(1-q_i)H(R_i)-q_i e_i(t)\right].
\end{equation}
Indeed, expand each information as $H(J_i\mid C)-H(J_i\mid C,\secret,J_{-i})$. Bound the first term by the marginal and discard the subtracted entropy for fallback choices. Target $(i,j)$ is selected with probability $q_i/M_i$, independently of $A_{-i}$. Selection can bias its siblings. For a choice selecting this target, $(\mathcal D,Z_{A_{-i}})$ determines $(C,\secret,J_{-i})$. Take a fresh Bernoulli-$t$ sample $B'$ of the siblings, independent of the selection. Then
\[
 H(J_i\mid C,\secret,J_{-i})\ge H(Z_{ij}\mid\mathcal D,Z_{A_{-i}})
 \ge \E_{B'} H(Z_{ij}\mid\mathcal D,Z_{A_{-i}},Z_{B'}).
\]
The intermediate conditioning tuple omits the other current targets at $i$. The fresh sample therefore restores exactly the law in $e_i(t)$ after averaging over $A_{-i}$ and the uniform target index. This gives the lower bound $q_i e_i(t)$ for the subtracted term, also valid at $t=0$.

Since $h_i-e_i(t)\ge0$, replace $q_i(h_i-e_i(t))$ by $h_i-e_i(t)$ on the right of \eqref{eq:prior}. Integrating and using $\int_0^1(1-t)^{M_i}\dd t=1/m_i$ gives
\[
 \sum_iw_i\int_0^1(h_i-e_i(t))\dd t\ge Ls-\sum_i w_iH(R_i)/m_i.
\]
By \eqref{eq:m}, $M_i\ge\gamma K_{l-1}w_i$. Multiplying the last inequality by $\gamma K_{l-1}$ therefore yields
\[
 \sum_i M_i\int_0^1(h_i-e_i(t))\dd t
 \ge \gamma K_{l-1}Ls-\sum_i\frac{\gamma K_{l-1}w_i}{m_i}H(R_i)
 \ge \gamma K_{l-1}Ls-\sum_i H(R_i).
\]
Sum this expected saving over the 55 positions, charging the same $R_i$ once per position. Bound the initial exposures by their marginals. The chain rule gives \eqref{eq:saving}. Randomness here only averages inequalities on fixed ranks.
\end{proof}
\section{Bounding the Weights and the Number of Parties}\label{sec:weights}
\subsection{An Explicit Update}
Apply Lemma~\ref{lem:saving} to the projected realization in Lemma~\ref{lem:proj} conditioned on $U$ alone, for each fixed projection. It realizes $\Gamma_l$ by the argument for $t=0$. In $\Gamma_l$ mark the position of $R_i$ chosen in Lemma~\ref{lem:saving} for each active parent from level $l-1$. This choice is fixed by the tree, independently of every projection. Let $\delta_j=1$ at the marked positions and zero elsewhere. There are no marks at $l=0$. Marks are active and have their parent's label. Define
\[
 D=1+55\gamma/G,\qquad D_l=\begin{cases}1&l=0,\\D&l\ge1.\end{cases}
\]
With indices now referring to level $l$, the new weight on child $x$ of copy $j$ of an active $i$ is
\begin{equation}\label{eq:update}
 w'_{ijx}=\frac{(w_i-u_i)c_{i,x}
       +\bigl(u_i+(1+55\delta_i)/K_l\bigr)\lambda_{i,x}}{m_iD_l}.
\end{equation}
A waiting party whose share is unchanged receives $1/(K_lD_l)$ and becomes active.

\begin{lemma}\label{lem:update}
Assume \eqref{eq:ind} at every level through $l$. The new weights are nonnegative, vanish on the new waiting parties and preserve \eqref{eq:ind} with the same $L$. In particular $W_l\ge(1/(3D))^l$.
\end{lemma}
\begin{proof}
For $l\ge1$ the negative term in \eqref{eq:saving} divided by $K_l$ moves to the left of \eqref{eq:project} and changes $Ls$ to $DLs$. Each conditional singleton in \eqref{eq:saving} is bounded by its unconditioned rank. The projected singleton at an active $i$ averages to $\lambda_i\cdot e_i$, with multiplier $(1+55\delta_i)/K_l$. For a waiting party we charge its original unconditioned rank. Dividing by $D$ yields \eqref{eq:update}. At $l=0$ use subadditivity alone and divide by one. The update is independent of the realization, since $u_i$ is determined by the draw law. The support and sign assertions follow from $u_i\le w_i$ and the supports of $c_i,\lambda_i$. Their respective total masses are at least $1/3$ and exactly one. Thus $W_{l+1}\ge W_l/(3D)$ and $W_0=1$.
\end{proof}

\subsection{Bounding the Number of Parties}
Take either $q_i=d_i$ or $q_i=\one[d_i<B]$. Put
\begin{equation}\label{eq:quantities}
 U_l=\sum_iq_iw_i,\qquad X_l=\frac{\sum_{i\ \rm active}q_i}{K_l},\qquad
 V_l=\frac{\sum_iq_i}{K_l}.
\end{equation}
Here $U_l$ is a scalar, distinct from the tuple of revealed shares in Section~\ref{sec:project}. We use the following parameters.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}\toprule
Multiplier & $\kappa$ & $A$ & $N$ & $m$\\\midrule
Product $d_i$ & $96/99$ &55&104&$\sal$\\
Below threshold $\one[d_i<B]$ & $33/99$ &22&71&$r$\\\bottomrule
\end{tabular}
\end{center}
For a copy at $i$, the sums of child multipliers over active positions and all positions are bounded by $Aq_i$ and $Nq_i$. The sums of $c_i$ and $\lambda_i$ against child multipliers are at most $\kappa q_i$ and exactly $q_i$, respectively. For $d_i$ these statements follow from Proposition~\ref{prop:gates}. For the indicator, labels never decrease, and any party still below threshold uses the grouped gate. Both pivot factors equal one.

\begin{lemma}[Two growth rates]\label{lem:growth}
For either row, $\max\{U_l,X_l,V_l\}=O(m^l)$ uniformly in $l,B,K_0,L$ and the initial number of parties under the assumptions of Section~\ref{sec:round}.
\end{lemma}
\begin{proof}
\setlength{\abovedisplayskip}{7pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 1pt}
By Lemma~\ref{lem:update}, $K_lW_l\ge10^6$ because $G>3D$. Hence $T/W_l\le(1+10^{-6})K_l$. Put $a=1.050002$, so
\[
 m_i\le aK_l w_i+8,\qquad u_i\le 1.1/K_l .
\]
The second inequality follows from the uniform excess estimate of Appendix~\ref{app:tail}, since $N_i(T)$ has binomial mean $T w_i/W_l$ and capacity $m_i-1$ in \eqref{eq:overflow}.

For $l\ge1$, summing \eqref{eq:update} with multipliers and counting children gives
\begin{align}
 D U_{l+1}&\le\kappa U_l+1.1(1-\kappa)X_l+V_l+55X_{l-1}/G,\label{eq:recur1}\\
 G X_{l+1}&\le A(aU_l+8X_l)+V_l,\label{eq:recur2}\\
 G V_{l+1}&\le N(aU_l+8X_l)+V_l.\label{eq:recur3}
\end{align}
For child multipliers $q_{ix}$ the first two terms follow from
\[
 (w_i-u_i)\sum_x q_{ix} c_{i,x}+u_i\sum_x q_{ix}\lambda_{i,x}
 \le q_i\left[\kappa w_i+(1-\kappa)u_i\right].
\]
All projected shares contribute $V_l$ once. Marks have total multiplier $K_{l-1}X_{l-1}$ because each retains its parent's label. The waiting parties become active again without changing their labels. Their contribution to \emph{each} count in \eqref{eq:recur2} and \eqref{eq:recur3} is $V_l-X_l\le V_l$. At $l=0$ use $D_0=1$ and omit the marks term.

For each row let $Q=Gm$ and take $x,v>0$ from Appendix~\ref{app:rates}. Define
\begin{align}
 R_U&=Dm-\kappa-1.1(1-\kappa)x-v-55x/Q,\label{eq:vector}\\
 R_X&=Qx-A(a+8x)-v,\qquad R_V=Qv-N(a+8x)-v.\label{eq:margin}
\end{align}
All three quantities are positive by the rational comparisons in Appendix~\ref{app:rates}. In particular, the total count requires $(Q-1)v\ge N(a+8x)$.

We claim $(U_l,X_l,V_l)\le C m^l(1,x,v)$ coordinatewise with $C=400$. At level zero all coordinates are at most one. Appendix~\ref{app:rates} checks both initial levels. Suppose the bounds hold through $l\ge1$. Since $m^{l-1}/G=m^l/Q$, substitution in \eqref{eq:recur1}--\eqref{eq:recur3} gives
\[
 (DU_{l+1},GX_{l+1},GV_{l+1})
 \le C m^l\bigl(Dm-R_U,\ Qx-R_X,\ Qv-R_V\bigr).
\]
Dropping the three subtractions and dividing by $D,G,G$, respectively, proves the claim at $l+1$.
\end{proof}

\subsection{The Ungrouped Construction}
\begin{proof}[Proof of Theorem~\ref{thm:unit}]
Take $\Gamma_0$ to be one party, $K_0=10^6$, $L=1$ and $B=1$. Every label stays one. The product row of Lemma~\ref{lem:growth} gives $W_k=O(\sal^k)$ and $O((G\sal)^k)$ parties. By \eqref{eq:ind} the maximum normalized share rank is at least $1/W_k$, hence $\sigma(\Gamma_k)=\Omega(\sal^{-k})$. All dual gates have simultaneous costs at most one, and their AND combinations preserve this bound by Section~\ref{sec:comp}. The universal lower bound gives $\sigma(\Gamma_k^*)=1$.

Take $k=\floor{\log_{G\sal}(n/C)}$ for a sufficiently large absolute $C$ and pad to exactly $n$ parties as in Section~\ref{sec:comp}. This gives the asserted exponent. For the port claim let $\kappa(\Gamma)$ denote the minimum largest singleton rank among all polymatroids realizing \eqref{eq:access} with secret rank one. For nontrivial structures $1\le\kappa(\Gamma)\le\sigma(\Gamma)$. Mart{\'i}-Farr{\'e} and Padr{\'o} prove that $\kappa$ is dual invariant and that $\kappa=1$ characterizes matroid ports \cite[Theorems 3.9 and 4.4]{mp}. Apply these results to the final pair. If desired, discard all nonpivotal parties before padding. They are the same on both sides.
\end{proof}

\begin{remark}[Attainment]\label{rem:attain}
We can even require a ratio-one dual on which the infimum is unattained in the finite-alphabet model. Reserve nine of the $n$ places. Pad the tree to $n-9$ and form the disjoint OR of its ratio-one side with the nine-party ratio-one example in \cite[Theorem 6.1]{peng}. Restriction to those nine parties alone in any ideal scheme would contradict the cited nonattainment. The other side contains the old hard instance by restriction of an AND. This variant says nothing about attainment for the seed itself.
\end{remark}

\clearpage
\section{Asymmetric Amplification}\label{sec:asym}
\subsection{Bounding the Information Ratio of the Dual}
We use both rows of Lemma~\ref{lem:growth} for the same tree. We count parties below the threshold directly. Above it, we divide the sum of the labels by the threshold.

\begin{proposition}[Finite-depth bounds]\label{prop:finite}
Fix depth $k$ and $1\le b\le\sal/r$, and set $B=b^k$ for all rounds. Suppose $\Gamma_0$ satisfies \eqref{eq:ind} with weights of total mass one and $\sigma(\Gamma_0^*)=C_0$. Then
\begin{align}
 n(\Gamma_k)&=O\bigl(K_0(G\sal/b)^k\bigr),&
 \sigma(\Gamma_k)&=\Omega\bigl(L(b/\sal)^k\bigr),&
 \sigma(\Gamma_k^*)&\le 11C_0 b^k .\label{eq:finite}
\end{align}
The implicit constants are absolute. At $b=1$ the factor $11$ can be dropped.
\end{proposition}
\begin{proof}
For every label $d$ we have $1\le\one[d<B]+d/B$. Apply both rows of the lemma, first to weights and then to counts. We obtain
\[
 W_k=O(r^k+\sal^k/B),\qquad
 n(\Gamma_k)=O\bigl(K_0G^k(r^k+\sal^k/B)\bigr).
\]
The restriction $b\le\sal/r$ gives $r^k\le(\sal/b)^k$. The weight inequality implies $\sigma(\Gamma_k)\ge L/W_k$.

A branch starts at label one. A grouped step multiplies the label by at most eleven. Once the threshold is met all further factors are one. Thus no label exceeds $11B$. At $B=1$ every label is one. Applying \eqref{eq:composition} at every substitution, each OR becomes an AND, whose splitting cost per copy is one. The individual dual cost bound at a leaf is therefore $C_0$ times its label. All bounds here are for infima, by the fixed-tree limit in Section~\ref{sec:comp}.
\end{proof}

When we start with a single party, the quotient in \eqref{eq:finite} is $\Omega(\sal^{-k})$ for every $b$. Increasing $b$ reduces the growth factor for the number of parties from $G\sal$ to $G\sal/b$. With
\[
 P_b=G\sal/b,\qquad \beta=\log_{P_b} b
\]
we have $\log_{P_b}(1/\sal)=(1+\beta)\alpha_0$. As $b$ increases from one to $\sal/r$, $\beta$ increases continuously from zero to $\beta_*$. Taking $k=\floor{\log_{P_b}(n/C)}$ and padding gives the tradeoff with a dual \emph{upper} bound $O(n^\beta)$. At the endpoint it gives exponent $\alpha_*$ using $O(n^{0.1164})$ dual cost. This argument neither proves a matching lower bound for this tree's dual nor uses the superpolynomial lower bound.

\subsection{Placing the Optimum in a Specified Interval}\label{sec:cal}
B{\l}asiok et al. \cite[Theorem 1]{bl} give numbers $\eps_m\to0$ such that for every sufficiently large $m$ there is an $m$-party access structure $\Gamma$ for which every perfect discrete scheme satisfies
\begin{equation}\label{eq:bl}
 \max_i H(Y_i)\ \ge\ m^{(1/2-\eps_m)\log_2\log_2 m} H(\secret).
\end{equation}
For fixed $0<\eta<1$ and $m=\ceil{n^\eta}$ this gives $\sigma(\Gamma)>n$ for all sufficiently large $n$.

\begin{lemma}[Choosing the initial cost]\label{lem:cross}
Suppose some $m$-party structure has complexity greater than $n$. For each real $1\le D'\le n$ there is an $m$-party structure of complexity in $(D'-1,D']$. There is also a structure $\Gamma_0$ on $2m$ parties with
\[
 \sigma(\Gamma_0)=\sigma(\Gamma_0^*)=L\in(D'-1,D']
\]
and weights of total mass one satisfying \eqref{eq:ind}.
\end{lemma}
\begin{proof}
Start with the conjunction of all $m$ parties. Add the authorized sets of the given structure in decreasing order of size, omitting the full set. Each step is an OR with a conjunction, which increases the complexity by at most one, even when inputs overlap. The dual step is an AND with a disjunction. By Section~\ref{sec:comp} both optima start at one and each can increase by at most one per step. In the sequence of structures $\Gamma$, stop just before the first value of $\sigma(\Gamma)$ larger than $D'$. The preceding value lies in the required interval. No monotonicity of complexity is needed.

Do this separately for the first crossing by $\max(\sigma(\Gamma),\sigma(\Gamma^*))$. On disjoint sets of parties let $\Gamma_0=\Gamma\lor \Gamma^*$ for this predecessor. By the disjoint OR and AND formulas both complexities equal the preceding maximum $L$.

For the weight assertion consider all almost-entropic ranks satisfying the access equalities of $\Gamma_0$, allowing secret rank zero. Their images
$(H(Y_i)-LH(\secret))_i$ form a convex cone. It cannot meet the open negative orthant. For $H(\secret)>0$ this follows by normalization and Peng's Corollary 1.2, and for $H(\secret)=0$ it follows by nonnegativity. A separating nonnegative vector, normalized to sum one, gives \eqref{eq:ind}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:trade}]
Write $D_n=n^\beta$. For $0<\beta\le\beta_*$ choose $b$ with $\log_{P_b}b=\beta$. Start with one party and take $k=\floor{\log_{P_b}(n/C)}$. Choose $C$ sufficiently large, depending on $\beta$, that the tree uses at most $n/2$ parties and $11 b^k\le 11(n/C)^\beta\le D_n$. Its hard complexity is at least a constant times $(b/\sal)^k$. Since $b^k=\Theta(D_n)$, division by $D_n$ gives $\Omega(n^{(1+\beta)\alpha_0})$.

For $\beta_*\le\beta\le1$ fix $0<\eta<1$ and set
\[
 m=\ceil{n^\eta},\quad b=\sal/r,\quad P_b=Gr,\quad
 k=\floor{\log_{Gr}(n/(Cm))},\quad D'=\frac{D_n}{11 b^k}.
\]
Then $b^k=\Theta(n^{(1-\eta)\beta_*})$ and $D'\to\infty$, so $1\le D'\le n$ for large $n$. By \eqref{eq:bl} and Lemma~\ref{lem:cross}, start from a structure on $2m$ parties with both complexities equal to $L\in(D'-1,D']$. Set $K_0=10^6(2m)$. The constants in Proposition~\ref{prop:finite} are uniform, so for sufficiently large fixed $C$ the tree again has at most $n/2$ parties. Its dual costs at most $11Lb^k\le D_n$, and
\[
 \frac{\sigma(\Gamma_k)}{D_n}
 =\Omega\!\left(\frac{L(b/\sal)^k}{D_n}\right)
 =\Omega(\sal^{-k})
 =\Omega\!\left(n^{(1-\eta)\alpha_*}\right).
\]
The initial cost raises both sides by comparable factors. The small exponent loss is from allocating parties to the starting structure.

In either case use Lemma~\ref{lem:cross} once more, with $D'=D_n$ and $m=\ceil{n^\eta}$ on fresh parties (take, for example, $\eta=1/2$ in the first case). Form the OR of this extra structure with the tree's dual. Its complexity lies in $(D_n-1,D_n]$. The resulting hard side is an AND and retains the tree lower bound by restriction. There is room since $m=o(n)$. Pad to $n$ parties. With $\eta=1/5000$, Appendix~\ref{app:rates} gives $(1-\eta)\alpha_*>1/320$. At $\beta=1$, multiplying by $\sigma(\Gamma^*)>n-1$ gives $\sigma(\Gamma)=\Omega(n^{1+1/320})$.
\end{proof}

\clearpage
\section{Transferring Lower Bounds to Matroid Ports}\label{sec:ports}
\begingroup
\setlength{\abovedisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 1pt}
\begin{proof}[Proof of Corollary~\ref{cor:transfer}]
Let $\Gamma$ be an access structure over $P=\{p_1,\ldots,p_n\}$. Take $g(A)=n|A|-\binom{|A|}{2}$ from Csirmaz \cite[Theorem 3.5]{cs97}. The last comparison on p.~230 is reversed in print. The required direction follows from
\[
 g(A)+g(B)-g(A\cap B)-g(A\cup B)=|A\setminus B|\,|B\setminus A|.
\]
This is at least one if $A,B\in \Gamma$ and $A\cap B\notin \Gamma$, since then $A,B$ are incomparable. A single addition increases $g$ by $n-|A|\ge1$. By \cite[Propositions 2.2--2.3 and the converse after 2.3]{cs97}, we obtain an integer polymatroid on $P\cup\{o\}$ by setting
\[
 f(A)=g(A),\qquad f(Ao)=g(A)+\one[A\notin \Gamma]\qquad(A\subseteq P).
\]
The singleton rank is one for the dealer and $n$ for each party. Helgason's expansion \cite{hel} as in Csirmaz \cite[Theorem 12(a)]{cs} leaves $o$ intact and gives $n$ blocks $C_i$ of size $n$. For $C_A=\bigcup_{i\in A} C_i$, equation~\eqref{eq:natural} gives
\[
 r(o\mid C_A)=f(Ao)-f(A)=\one[A\notin \Gamma].
\]
Hence $C_A$ is authorized exactly when $A\in \Gamma$. Add $N-n^2$ parallel copies of a pivotal point. This preserves all ranks on the original points. Let $\widehat{\Gamma}$ be the port at $o$ of this enlarged matroid.

Let $\widehat{\Pi}$ be any perfect secret-sharing scheme realizing $\widehat{\Gamma}$, with secret domain $S$ and share domains $\widehat S_e$. We construct a scheme $\Pi$ realizing $\Gamma$. The dealer runs $\widehat{\Pi}$ on the same secret $s$ and random string $r$ and gives party $p_i$ the tuple
\[
    \share_i=\widehat{\Pi}_{C_i}(s;r).
\]
We ignore the added parallel copies. For every $A\subseteq P$, the parties in $A$ receive exactly the shares of $C_A$. Since $A\in\Gamma$ if and only if $C_A\in\widehat{\Gamma}$, correctness and security follow from those of $\widehat{\Pi}$. Party $p_i$ receives $n$ shares, and hence
\[
   \sigma(\Gamma)\le \sigma(\Pi)
        \le \frac{\max_{i\in[n]}\sum_{e\in C_i}\log|\widehat S_e|}{\log|S|}
        \le n\,\sigma(\widehat{\Pi}).
\]
Taking the infimum over $\widehat{\Pi}$ proves the claim. If every party is required to be pivotal, we first delete the nonpivotal points and then add parallel copies to obtain $N$ parties. Deleting a nonpivotal point preserves the optimal information ratio since that party can be given a constant share.
\end{proof}

The transfer requires no entropicity assumption on $f$. In particular, suppose that for every sufficiently large $n$ some $n$-party structure $\Gamma_n$ satisfies $\sigma(\Gamma_n)\ge L(n)$. Then for every sufficiently large $N$ there is an $N$-party port $\widehat{\Gamma}_N$ with
\[
 \sigma(\widehat{\Gamma}_N)\ge \frac{L(\lfloor\sqrt N\rfloor)}{\lfloor\sqrt N\rfloor}.
\]

\begin{proof}[Proof of Corollary~\ref{cor:port}]
Put $n=\lfloor\sqrt N\rfloor$. By B{\l}asiok et al.\ \cite[Theorem 1]{bl}, we may take $L(n)=n^{(1/2-\eps_n)\log_2\log_2 n}$ in Corollary~\ref{cor:transfer}, as in \eqref{eq:bl}. Hence
\[
 \log_N\sigma(\widehat{\Gamma}_N)\ge
 \frac{\log n}{\log N}
  \left((1/2-\eps_n)\log_2\log_2 n-1\right)
 = (1/4-o(1))\log_2\log_2 N,
\]
since $\eps_n\to0$, $\log n/\log N\to1/2$ and $\log_2\log_2 n=\log_2\log_2 N-1+o(1)$.
\end{proof}

\endgroup
\clearpage
\section{Conclusions and Open Problems}\label{sec:end}
In this paper, we proved that the optimal information ratios of an access structure and its dual can differ by a polynomial factor in the number of parties. We obtained such a separation even when the optimal information ratio of the dual is one. We also showed that allowing the information ratio of the dual to grow improves the separation obtained by our construction. We conclude with three open problems.

\lead{A superpolynomial separation}
Does there exist a family of $n$-party access structures $(\Gamma_n)_{n\ge1}$ such that
\[
   \frac{\sigma(\Gamma_n)}{\sigma(\Gamma_n^*)}=n^{\omega(1)}\,?
\]
Corollary~\ref{cor:port} gives a superpolynomial lower bound for matroid ports. To use this lower bound to obtain a superpolynomial separation, it would suffice to prove a polynomial upper bound for the duals of the same ports. The construction in Corollary~\ref{cor:transfer} controls the shares obtained by grouping parties. It gives no such upper bound for the duals.

\lead{Duality of ideal access structures}
Can one strengthen Theorem~\ref{thm:unit} by requiring that $\Gamma^*$ admit an ideal secret-sharing scheme? In our proof, for every $\eps>0$ we obtain a perfect scheme for $\Gamma^*$ with information ratio at most $1+\eps$. The domain of secrets can depend on $\eps$. Even a single access structure $\Gamma$ such that $\Gamma^*$ is ideal and $\sigma(\Gamma)>1$ would disprove Csirmaz's second conjecture. Csirmaz \cite[Theorem~19]{cs} proved that this conjecture is equivalent to closure of entropic matroids under duality. Here a matroid is entropic if a positive multiple of its rank function is an entropy vector.

\lead{Improving the exponents}
How large a polynomial separation can one obtain when $\sigma(\Gamma^*)=1$? How much can one gain by allowing $\sigma(\Gamma^*)$ to grow with $n$? In our two constructions, the guaranteed separation after $k$ iterations is $\Omega(\sal^{-k})$. The improvement comes from reducing the number of parties needed for the same number of iterations. It would be interesting to find a weighted inequality with a smaller sum of coefficients, or to reduce the number of copies needed to apply the inequality in each iteration.
\clearpage
\appendix
\setlength{\abovedisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 1pt}
\section{An Almost-Entropic Certificate for the Basic Construction}\label{app:seed}
This appendix proves the first assertion of Lemma~\ref{lem:certificate}. All data for verifying the certificate appear below. We check the equalities using exact rational arithmetic and the strict inequalities using rational intervals with outward rounding.

\subsection{Probability Laws}
Use the bit-mask order of Section~\ref{sec:seed}. For each row of the following table put $J=F+B-C$. The capital letters are local mass parameters.
\begin{center}
\small
\begin{tabular}{@{}rrrrrrr@{}}\toprule
$B$&$C$&$D$&$E'$&$F$&$G'$&$H'$\\\midrule
14194&7246&9788&289868&1161323&2634872&3749674\\
16963&5576&21433&510629&1062540&2006253&4409895\\
1958&6181&6986&8119&70167&123253&186657\\
3953&2415&4014&11829&60825&108658&177574\\
3012&5255&25872&52425&364646&892369&1000100\\
12981&27211&71774&318053&1440249&3031265&3683576\\\bottomrule
\end{tabular}
\end{center}
Assign the following masses to the indicated words in the order $abcde$, and normalize by the sum of all 16 masses. Other words have probability zero.
\begin{center}
\begin{tabular}{@{}cc@{\qquad}cc@{\qquad}cc@{\qquad}cc@{}}\toprule
Word&Mass&Word&Mass&Word&Mass&Word&Mass\\\midrule
$00011$&$C$&$01011$&$J$&$10010$&$D$&$11010$&$G'$\\
$00021$&$H'$&$01021$&$E'$&$10011$&$F$&$11011$&$B$\\
$00111$&$F$&$01111$&$B$&$10101$&$H'$&$11101$&$E'$\\
$00112$&$D$&$01112$&$G'$&$10111$&$C$&$11111$&$J$\\\bottomrule
\end{tabular}
\end{center}
For law $j$ let $H_j$ be its entropy vector and set
\[
 f_j=H_j-\sum_{i\in E}H_j(i\mid E\setminus\{i\})r_{\{i\}},\qquad 1\le j\le6.
\]
These are almost entropic by tightening. Set $(f_7,f_8,f_9,f_{10})=(r_9,r_{12},r_{21},r_{29})$, using masks for the subscripts. Define the ordered list
\[
 \mathcal P_0=(7,8,17,20,12,21,24,10,13,19)
\]
and let $w$ solve the ten equations $\sum_jw_j f_j(T)=h(T)$ for $T$ in that order. We will verify invertibility and positivity below. Put $f=\sum_j w_j f_j$ and
$\mathcal E=\{1,2,3,4,6,16,18\}$. We claim
\begin{equation}\label{eq:seedexact}
 f(T)=h(T)\quad(T\notin\mathcal E),\qquad
 f(T)>h(T)\quad(T\in\mathcal E).
\end{equation}

\subsection{Exact Equalities}
Let $\tau$ exchange $a$ and $c$. In each of the six laws the marginals on $A$ and $\tau(A)$ have the same multiset of positive probabilities for every $A\subseteq E$. The following conditional mutual informations vanish.
\begin{align*}
 I(a;b\mid Z)&= I(b;c\mid Z)=0\qquad (Z\subseteq\{d,e\}),\\
 I(a;c\mid de)&=I(d;e\mid ac)=I(d;e\mid abc)=0 .
\end{align*}
These are rational checks. With $M_T(x)$ the sum of masses of words agreeing with $x$ on $T$, verify $M_{ijZ}(x)M_Z(x)=M_{iZ}(x)M_{jZ}(x)$ on each positive word for each listed triple $i,j,Z$. The conditional product law has total mass one, so equality on the support suffices. Tightening preserves these identities and the rank symmetry. They are imposed only on the combination of the first six vectors.

Here is an exact row reduction check that avoids inferring equality from small numerical errors. Put $\mathcal T=\{T\subseteq E:|T|\ge2\}$ and $\mathcal F=(9,12,21,29)$. A tightened rank $g$ has coordinates in the basis $r_T$ with coefficients
\[
 a_T=-\sum_{V\subseteq T}(-1)^{|T|-|V|}g(E\setminus V)
 \quad(T\ne\varnothing).
\]
This is M\"obius inversion applied to $g(E)-g(E\setminus V)$. Singleton coefficients vanish after tightening. For $|T|\ge2$ one may use the original entropy in the formula since singleton terms cancel.

Use 26 columns indexed by $\mathcal T$ and four further columns indexed by $\mathcal F$ (kept separate even for repeated masks). Let $C(A)$ be the row $\one[A\cap T\ne\varnothing]$ on these 30 columns. Construct a matrix $J_0$ by the following rules, appending a final right-hand side column.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each of the eleven vanishing mutual informations above, use the row
$\one[i,j\in T,\ T\cap Z=\varnothing]$ on the first 26 columns and zeros elsewhere, including the right-hand side.
\item For every $A$ containing $a$ and omitting $c$, take $C(A)-C((A\setminus\{a\})\cup\{c\})$ on the first 26 columns and zero on all remaining columns.
\end{enumerate}
For a list of masks $\mathcal S$ let $J(\mathcal S)$ append to $J_0$ the rows $(C(T),h(T))$ for $T\in\mathcal S$. Ordinary rational elimination gives
\[
 \operatorname{rank}J_0=14,\quad
 \operatorname{rank}J(\mathcal P_0)=24,\quad
 \operatorname{rank}J(2^E\setminus\mathcal E)=24 .
\]
For reproducibility, process columns from left to right, move the first available nonzero row to the next pivot position, normalize it and subtract multiples from all lower rows. The ranks count the pivots including the right-hand side column. The row spaces of the latter two augmented systems therefore agree. This proves all the equalities in \eqref{eq:seedexact} once the square system has a solution.

\subsection{Strict Comparisons by Rational Intervals}
The following algorithm gives bounds with directed rounding. Store both endpoints in multiples of $10^{-36}$, rounding outwards after each addition, multiplication or reciprocal. Enclose each rational by floor and ceiling on this mesh. For each nonzero marginal probability $p$, take $x=2^m p\in[1,2)$ with integer $m\ge0$. Compute the entropy summand as $p(m-\ln x/\ln 2)$ using
\[
 2\sum_{k=0}^{41}\frac{t^{2k+1}}{2k+1}\le\ln x
 \le 2\sum_{k=0}^{41}\frac{t^{2k+1}}{2k+1}+10^{-36},
 \qquad t=(x-1)/(x+1).
\]
This also holds at $x=2$ since the tail is at most $2\cdot3^{-85}/(85(1-1/9))$. Form $t$ as a rational before enclosing it. Generate powers by multiplying by $t^2$ at each step. Compute the coefficients $a_T$ from the marginal entropies and sum the coefficients for sets meeting the required mask.

Use interval Gauss--Jordan elimination on $(f_j(T))_{T\in\mathcal P_0,1\le j\le10}$ with the column $h(T)$ appended. At each step swap the current row with the indicated row of the current matrix, counting from one. Divide the full pivot row by the pivot interval and eliminate the column from all other rows. The successive swap indices are
\[
 (1,2,3,8,7,6,8,8,10,10).
\]
Every pivot interval is disjoint from $[-0.023,0.023]$. For the resulting weight intervals the lower and upper endpoints give identical floors after multiplication by $10^6$, namely
\[
 (560929,292668,9541861,1699916,8459228,1135964,132985,132985,456148,693503).
\]
In particular the weights are positive. With the full intervals, in increasing order of the masks in $\mathcal E$, lower bounds on $f(T)-h(T)$ are
\[
 (0.686,\ 2.183,\ 2.869,\ 0.686,\ 2.869,\ 7.007,\ 1.007).
\]
These bounds establish the strict comparisons in \eqref{eq:seedexact}.

Finally replace the coordinates of $f$ with caps $h(i)$ as in \eqref{eq:cap}. For $T\subseteq A$ the table gives $h(T)+\sum_{i\in A\setminus T}h(i)\ge h(A)$, checked by the $3^5$ choices of a nested pair. Thus the capped rank is at least $h$. Equality uses $T=A$ outside $\mathcal E$ and $T=\varnothing$ on $\mathcal E$, since there $h(A)=\sum_{i\in A}h(i)$. This proves almost entropicity.
\section{Uniform Control of Exhausted Draws}\label{app:tail}
\begin{lemma}
Let $Z$ be binomial of mean $z$ and $u=6+\ceil{1.05z}$. Then $\E(Z-u)_+\le 1.1$.
\end{lemma}
\begin{proof}
Replace one Bernoulli summand at a time by an independent Poisson variable of the same mean. Given the remaining summands, the line through the values at zero and one of the convex excess function lies below it on nonnegative integers. Thus the expectation can only increase. By adding another independent Poisson variable increase the mean to $\mu=20(u-6)/21\ge z$. The case $u=6$ is immediate.

For $u\ge7$ let $P$ be Poisson of mean $\mu$ and put
\[
 y=\frac{(u-\mu)^2}{u+\mu},\qquad
 t_0=1,\qquad t_j=t_{j-1}\frac{\mu}{u+j}.
\]
Stirling's lower bound $u!\ge\sqrt{2\pi u}(u/e)^u$ and
$\ln x\ge2(x-1)/(x+1)$ for $x\ge1$ give
\[
 \Pp(P=u)\le\frac{\exp[-u\ln(u/\mu)+u-\mu]}{\sqrt{2\pi u}}
 \le\frac{e^{-y}}{\sqrt{6.28u}} .
\]
The ratio of successive masses above $u$ is at most $20/21$. For any $J\ge0$, summing a geometric tail and its first moment yields
\begin{equation}\label{eq:poiss}
 \E(P-u)_+\le\frac{e^{-y}}{\sqrt{6.28u}}
 \left(\sum_{j=1}^J j t_j + t_J(20J+420)\right).
\end{equation}
For $u>5000$ take $J=0$. Since $y\ge u/(21\cdot41)$ and $e^y\ge1+y$, the upper bound is already less than one using $420^2<6\cdot5000(1+5000/861)^2$.

For completeness the finite check for $7\le u\le5000$ can be made with the following integer recurrence. Use $J=240$, $F=10^{16}$, $T_0=F$ and compute
\[
 T_j=\ceil{\frac{20(u-6)T_{j-1}}{21(u+j)}},\quad
 A=\sum_{j=1}^{240}j T_j+5220T_{240},\qquad
 B=\sum_{i=0}^{15}y^i/i! .
\]
For each of the 4994 integers the rational comparison
$A^2<(11/10)^2(628/100)u F^2B^2$ holds. To check this inequality using integers, write $B=p/q$ with $q>0$ and multiply both sides by $10^4q^2$. Since $T_j/F\ge t_j$ and $B\le e^y$, \eqref{eq:poiss} proves the lemma.
\end{proof}

\section{Exact Exponent Comparisons}\label{app:rates}
Use $G,r,\sal$ from Section~\ref{sec:strategy}. Take $a=1.050002$, $Q=Gm$ and $D=1+55(1.05)/G$. The following values of $x,v$ are exact. Substitution in \eqref{eq:vector}--\eqref{eq:margin} gives the two rightmost columns exactly and the indicated strict lower bounds on $R_U$.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}\toprule
$m$ & $x$ & $v$ & Lower bound on $R_U$ & $R_X$ & $R_V$\\\midrule
$0.3453$ & $0.003235$ & $0.010437$ & $0.0000736$ & $0.001523600$ & $0.004538320$\\
$0.972565$ & $0.002863$ & $0.005413$ & $0.00000128$ & $0.015173214$ & $0.019643114$\\\bottomrule
\end{tabular}
\end{center}
In row order the exact $R_U$ values are $14376129/195209600000$ and $12687347573/9896821440000000$. For the initial levels of Lemma~\ref{lem:growth}, both rows satisfy $400\min\{1,x,v\}\ge1$ and
\[
 \bigl(\kappa+1.1(1-\kappa)+1,\ A(a+8)+1,\ N(a+8)+1\bigr)
 \le 400\,(m,Qx,Qv)
\]
coordinatewise. The left side bounds $(U_1,GX_1,GV_1)$ by the first-round recurrences since $U_0,X_0,V_0\le1$. These bounds count all parties, including those of weight zero.

With $P=Gr=7320.36$ the remaining rational comparisons are
\begin{align*}
 (G\sal)^{10}\sal^{3571}&<1,&
 (\sal/r)^{2500}&<P^{291},\\
 P\sal^{320}&<998/1000,& P(998/1000)^{4999}&<1 .
\end{align*}
Taking logarithms in the first line gives $\alpha_0>10/3571$ and $\beta_*<291/2500$. The second line implies $P^{5000}\sal^{320\cdot4999}<1$, so $(4999/5000)\alpha_*>1/320$. No decimal logarithm is used in these certifications.

\clearpage
\phantomsection\pdfbookmark[1]{References}{refs}
\let\origbibliography\thebibliography
\renewcommand{\thebibliography}[1]{%
  \origbibliography{#1}%
  \setlength{\itemsep}{3pt plus 1pt minus .5pt}%
  \setlength{\parsep}{0pt}}
\bibliographystyle{plain}
\bibliography{duality}
\end{document}